\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=152mm,top=26mm,bottom=26mm,headheight=18pt,headsep=10pt,footskip=27pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,enumitem,fancyhdr,titlesec}
\definecolor{ink}{HTML}{18344A}
\definecolor{sea}{HTML}{09625C}
\definecolor{quiet}{HTML}{526774}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={Absolute Hodge classes and the Mumford-Tate conjecture},pdfauthor={AI-generated research draft}}
\usepackage{bookmark}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.6em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{3.2ex plus .7ex minus .2ex}{1.15ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .5ex}{.9ex}
\titleformat{\paragraph}[runin]{\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{1.55ex}{.48em}
\setlist{leftmargin=1.75em,itemsep=.4em,topsep=.4em,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\dR}{\mathrm{dR}}

\newcommand{\size}{\operatorname{size}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Hdg}{\operatorname{Hdg}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\one}{\mathbf 1}

\newcommand{\MT}{\operatorname{MT}}
\newcommand{\GL}{\operatorname{GL}}

\newtheorem{mainresult}{Theorem}

\numberwithin{equation}{section}
\newcommand{\route}[2]{\hyperref[#1]{\textcolor{sea}{\textbf{#2}}}}
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\footnotesize\bfseries\color{sea} ARITHMETIC GEOMETRY\hfill RESEARCH DRAFT \quad 13 DECEMBER 2026}
\par\vspace{3pt}\noindent{\color{sea}\rule{\textwidth}{.8pt}}\par\vspace{13pt}
{\noindent\LARGE\bfseries\color{ink}Absolute Hodge classes and\\[3pt]the Mumford--Tate conjecture\par}
\vspace{6pt}
{\noindent\large\color{quiet}A common argument for smooth projective cohomology\par}
\vspace{13pt}
\noindent\textbf{Abstract.}
We give a proposed deduction of two comparison statements from
finite measurements of Hodge filtrations. A test on adjacent
intervals of digits detects a moving Galois translate of a Hodge
vector. Shifting the intervals detects the Hodge type of a
Galois-stable rational line. We use the first test in families
to descend the images of Hodge loci to the algebraic numbers.
For absolute Hodge classes we then compare conjugate embeddings
in a single family. For Mumford--Tate groups we apply the second
test to the determinant lines of spaces of polynomial equations.

\smallskip
\noindent\textbf{Status.}
This AI-generated manuscript takes the comparison results in the
December 2026 preprints \cite{ATG,A,M,Z,PS} as inputs.
The all-prime argument also uses the extension in
Appendix~\ref{sec:odd}. The proposed deductions, including that
extension, await independent verification.

\section{Two comparison statements}\label{sec:main}
For a smooth projective $X/\C$ and an integer $p\ge0$ set
\[
 V_B=H^{2p}(X(\C),\Q(p)),\quad V_{\dR}=H^{2p}_{\dR}(X/\C)(p),
 \quad c_X: V_B\otimes\C\xrightarrow{\sim}V_{\dR}.
\]
The twist makes the Hodge structure of weight zero.
Write $\sigma_{\dR}$ for algebraic base change and
$u_{\sigma,\ell}$ for transport in \'etale cohomology expressed
in the two Betti markings. Both statements below use the inputs
specified in Section~\ref{sec:inputs}.

\begin{mainresult}[Absolute Hodge classes]\label{thm:AH}
For every $e\in V_B$ of type $(0,0)$ and $\sigma\in\Aut(\C)$,
the class
\[
              e^\sigma=c_{X^\sigma}^{-1}\bigl(\sigma_{\dR}c_X(e)\bigr)
\]
is rational and of type $(0,0)$. For every prime $\ell$ one has
$u_{\sigma,\ell}(e\otimes1)=e^\sigma\otimes1$.
\end{mainresult}

The first conclusion is \cite[Conjecture~25]{CS}. The second uses
the simultaneous realizations of \cite[\S2]{D}. The proof also
treats embeddings $\C\hookrightarrow\C$. We work with integral
lattices modulo torsion after clearing a fixed denominator.

Let $K\subset\C$ be finitely generated over $\Q$ and let
$Y_i/K$ be smooth projective. Take a finite direct sum
$V=\bigoplus_i V_i$ with $V_i=H_B^{a_i}(Y_i(\C),\Q)(b_i)$.
Identify its \'etale realization with $V\otimes\Q_\ell$ by
comparison. Let $\rho_\ell$ be the resulting Galois action.

\begin{mainresult}[Mumford--Tate groups]\label{thm:MT}
Let $G_{\ell,K}$ be the Zariski closure of the image of
$\rho_\ell$. For $M=\MT(V)$ one has
\[
              G_{\ell,K}^{\circ}=M_{\Q_\ell}
                    \qquad\text{in }\GL(V\otimes\Q_\ell)
\]
for every prime $\ell$.
\end{mainresult}

Here $M$ is the smallest rational algebraic subgroup containing
the Hodge homomorphism over $\mathbb R$. Use the convention that
$z\in\C^\times$ acts on type $(p,q)$ by $z^p\bar z^q$.
We can include a separate Tate line $\Q(1)$ and remove it at
the end by projection. This formulation includes joint realizations
of several varieties and total cohomology.

\subsection*{Structure of the argument}

\noindent\route{sec:inputs}{Common input.}
Sections~\ref{sec:inputs}--\ref{sec:shift} develop the finite
tests. A first changed digit at the middle of a short interval
would give an injection from a positive-size quotient into a
subgroup of size zero. Section~\ref{sec:loci} applies this
obstruction at the prime two to rule out isolated Hodge loci
at transcendental generic points. A transverse slice then gives
a field-of-definition result and a common specialization to
algebraic points.

\medskip
\noindent\route{sec:coord}{Theorem A.}
Sections~\ref{sec:coord}--\ref{sec:equality} use two sheets of a
quadratic map to detect the de Rham coordinates of a Hodge class.
A finite geometric construction places two conjugate embeddings
over the same centre. A single subgroup measurement tests
rationality and membership in a specified de Rham line. The
passage from algebraic points to complex points uses Principle B.

\medskip
\noindent\route{sec:rational}{Theorem B.}
Sections~\ref{sec:rational}--\ref{sec:spread} recover rational
equations for the connected arithmetic group. Frobenius weights
and exterior powers reduce the reverse inclusion to the shifted
line test. For the forward inclusion we give both a proof from
Theorem~\ref{thm:AH} and a proof using only the common
specialization result and the fixed-point Hodge tests.

\medskip
\noindent\route{sec:odd}{Odd primes.}
The de Rham conclusion of Theorem~\ref{thm:AH} and both
statements at two use the dyadic inputs alone. At odd primes
the second proof of Theorem~\ref{thm:MT} needs only
Hodge filtrations at number field points. Theorem~\ref{thm:AH}
also needs the comparison of a prescribed line across embeddings.
The varying-point argument throughout the paper is dyadic.

\section{Finite measurements of filtrations}\label{sec:inputs}

Our analytic inputs are the order and grading rules of
\cite[\S5.1]{M}, the flag and transport theorems of
\cite[Theorems~5.2--5.5]{M}, and the single-centre arithmetic
specialization theorem \cite[Theorem~10.1]{M}. For the
moving-point argument we use the approximation and index results
of \cite[\S\S2, 4, 6]{M}. The statements in \cite{M} use $\ell=2$.
Whenever we use their fixed-point versions at an odd prime, the
additional input is Proposition~\ref{prop:odd} of
Appendix~\ref{sec:odd}. The two parts of that proposition are
used separately. We specify the conventions so that the position
of a digit, the modulus of a finite group and its normalized
logarithmic size are unambiguous.

\subsection{Finite groups and the limiting order}
We take the macroscopic limit along a nonprincipal ultrafilter on
scales $k\to\infty$, with all ranks and the number of simultaneous
tests bounded. To contradict an estimate we can first restrict to
any subsequence where it fails. A quantity is of subpower size if
it is bounded by $k^{o(1)}$.

A band $[-B,R]$ consists of consecutive digits with positions
$j\log\ell/\log k$ in that interval. Use half-open cuts with
consistent rounding. When specifying the integer digit indices
directly we write $[a,b)_{\rm dig}$. For a lattice $\Lambda$ the
underlying finite group on this interval is two real copies of
\[
   \ell^{-b}\Lambda_\ell/\ell^{-a}\Lambda_\ell
              \simeq\Lambda_\ell/\ell^{b-a}\Lambda_\ell,
   \qquad \Lambda_\ell=\Lambda\otimes\Z_\ell.
\]
We call this group the wire, following \cite{M}. Labels are
characters of the wire. The two copies implement complex
coordinates with the signed pairing of \cite[\S5.1]{M}.
A subgroup residue is the graded object on a subgroup of the wire.
Write $X_H$ for the residue of the object $X$ on $H$ and $X/H$
for its quotient residue. We use the following rules.
\begin{enumerate}
\item The least and greatest objects on a finite group $A$, called
cold and hot, have sizes $0$ and $\lim\log|A|/\log k$ respectively.
Size is strictly increasing, is additive on products and is conserved
when grading along a subgroup. Successive residues on nested
subgroups are transitive. For $m$ digits the lowest $j$ digits
correspond on the wire to the subgroup of multiples of $\ell^{m-j}$.
\item A homomorphism $f$ gives an arrow $X\to Y$ precisely when
$f_!X\le Y$, equivalently $X\le f^!Y$. Pushforwards and pullbacks
preserve order. Arrows compose and add, and admit negatives.
To test an arrow into a subgroup compose with its inclusion.
To test an arrow out of a quotient precompose with its projection.
Pushforward preserves size under an injection and takes a hot
object to a hot object under a surjection \cite[Lemma~5.1]{M}.
\item The equality $\size(Y\vee f_!X)=\size Y$ tests the arrow
condition. The two sizes, products, joins, subgroup and quotient
residues and their finite compositions are permitted positive
primitive measurements in \cite[\S5.1]{M}.
\end{enumerate}

\subsection{Two filtrations and transport}
Write $L(V,F;G)$ for the state with active and dormant
descending flags $F,G$ from \cite[Theorem~5.2]{M}.
Put $h(F)=\sum_j j\dim\operatorname{gr}_F^j V$ and
$\operatorname{wt}(V)=\sum_j j\dim\operatorname{gr}_j^W V$.
On a sufficiently large band its size is
\[
 2R\dim V-\operatorname{wt}(V)+2\eta h(F)+2(1-\eta)h(G),
                  \qquad 0<\eta_0\le\eta\le1 .
\]
The active length $\eta$ may depend on the grid. A lattice map
with entries $k^{o(1)}$ preserving the weights and both flags
is an arrow on every band. Under the simultaneous frame hypotheses
of \cite[Theorem~5.2(4)]{M} the residue on a large band has the
induced weights and flags. The active frame and its inverse may
have norm $\exp(O(k^\beta))$, and the dormant ones must have
subpower norm in moving coordinates, where weight $m$ is rescaled
by a factor comparable to $k^{m/2}$. For a fixed subspace of a
pure space with fixed flags, this rescaling is scalar and fixed
adapted frames suffice. Both flags may be perturbed by
$o(e^{-Ck})$ for every fixed $C$ without changing the limiting state.

A rank-one space of weight $m$ with both flags concentrated at
zero gives a marker at position $m/2$. In signal distance this is
the reading of the label digits above $m/2$ up to $o(1)$ on
each band. In particular the unit $\one=\Q(0)$ has marker $P$
at zero. A Hodge state $L_H(V)$ uses the Hodge flag in both
positions. On the systems to which the comparison applies it
has the standard profile, meaning that its negative residue is
cold and its nonnegative residue hot. This assertion concerns
the two graded factors.

In \cite[Theorem~5.5]{M} the dormant flag is Hodge and the active
flag is given algebraically on de Rham cohomology with
$\nabla F^j\subset F^{j-1}\otimes\Omega^1$. Take the fixed model,
finite covers, extension of constants and lift required there
before forming the arithmetic image. A packet is a set of
embeddings into $\C$ of a finite data field over the fixed
embedding. Its mass is its cardinality divided by the absolute
degree of the data field. A bounded list of packets carries one
algebraic point into a chart near the chosen lift, converging to it
as the scale grows. For least mass $\delta$ and absolute logarithmic
height $h$ in fixed coordinates the required bounds are
\[
 1+h+\log k\le\delta k^\alpha,\qquad
 0<\alpha<1,\qquad
 \max(7/10,(1+\alpha)/2)<\beta_-<\beta_+<1.
\]
The theorem selects embeddings and grids giving equal limiting
sizes for the prescribed arithmetically transported measurements.
The subgroup, cut and map instructions must be specified before
selection. They can vary with $k$. Extending the field and
taking all lifts keeps packet masses unchanged. A small band can
be obtained by grading a large one at the last step.
Compatibility is imposed on the ambient system and on the finite
instructions. A rational Betti line used as a test need not be a
Hodge substructure.

\section{A separation test on finite quotients}\label{sec:marker}

We need two instances of the same fact about the digit marker.
In Section~\ref{sec:equality} it detects irrational coordinates
of a transported column. In Section~\ref{sec:rational} it detects
the rational subspace spanned by an arithmetic orbit.

Take a band $[-B,R]$ with $m$ digits, so $N=\ell^m=k^{B+R+o(1)}$.
Let $J$ be a product of rank-one markers with the same threshold
$a$ strictly inside the band, and let $A=(\Z/N\Z)^r$ be the
group of labels, with the two real copies already counted in $r$.
Let $L$ be $\ell$ to the number of digits below the threshold.
Then $L=k^{B+a+o(1)}$, and $J$ is within $o(1)$ in signal
distance of the partition into boxes of side $L$. Equip $A$
with the periodic sup norm, the minimum sup norm of an integral
lift.

\begin{lemma}[Separated characters]\label{lem:marker}
Let $\Delta$ be a subgroup of the wire, with annihilator
$G=\Delta^\perp\subset A$. If every nonzero element of $G$ has
norm at least $k^{B+a+\epsilon}$ for some fixed $\epsilon>0$,
then the quotient residue $J/\Delta$ is hot.
\end{lemma}

\begin{proof}
We give the calculation of \cite[proof of Lemma~6.2]{M} in
the form needed here. Give $A/G$ its quotient metric. Take a
maximal $L$-separated set and assign each point to a nearest
centre. Each cluster lies in the closed ball of radius $L$ and
contains the ball of radius $L/3$ about its centre. The quotient
map is injective on each ball of radius $2L$ and maps balls onto
balls. Each cluster therefore has cardinality comparable to
$L^r$, with constants depending only on $r$.

Choose a lift of each centre to $A$ and a section $s$ whose
values on its cluster are within $L$ of that lift. In coordinates
$x=s(z)+g$, the uniform label gives independent uniform $z\in A/G$
and $g\in G$. Compare the box reading $S$ with $S'$ which records
the cluster of $z$ and all of $g$. Each cell of $S'$ meets a bounded
number of boxes, including at the periodic boundary. Thus
$H(S\mid S')=O(1)$ for Shannon entropy $H$. The cell-size estimates
give $H(S')=\log|A|-r\log L+O(1)=H(S)+O(1)$. The chain rule gives
$H(S'\mid S)=O(1)$. The distance between the two readings is at most
\[
 \frac{\sqrt{H(S\mid S')}+\sqrt{H(S'\mid S)}}{\sqrt{\log k}}
       =o(1)
\]
in signal units by \cite[Lemma~D.2, equation (D1)]{A}.
The reading of $S'$ is a product with the hot factor on $G$.
Grading in the chosen coordinates is nonexpansive and fixes split
products. On the capped object it is independent of the section
\cite[\S D6 and Theorem~D.9]{A}. The factor on $G$ is the
quotient residue on the wire, proving the assertion.
\end{proof}

\begin{corollary}[A graph test]\label{cor:irr}
For $b\in\Z_\ell\setminus\Q$ define
\[
 \lambda_m(b)=\min\bigl\{\max(|u|,|v|)\mid
 (u,v)\in\Z^2\setminus\{(0,0)\},\ u+bv\equiv0\pmod{\ell^m}\bigr\}.
\]
There are infinitely many $m$ with $\lambda_m(b)\ge\ell^{m/4}$.
For $B>0$ and $R>3B$, take these $m$ and the nearest integers $k$
to $\ell^{m/(B+R)}$, adjusting the band cut by $o(1)$ to give
exactly $m$ digits. Then $(P\otimes P)/\Delta_b$ is hot, where
$\Delta_b$ is the graph of multiplication by $b$ on each copy.
\end{corollary}

\begin{proof}
Suppose that the lower bound fails for all sufficiently large $m$.
For each such $m$ take a relation
$(u_m,v_m)$ of norm less than $\ell^{m/4}$ with $v_m\ne0$.
The integer $u_mv_{m+1}-u_{m+1}v_m$ is divisible by $\ell^m$
and has absolute value at most $2\ell^{(2m+1)/4}<\ell^m$.
The ratios $-u_m/v_m$ are eventually constant, and differ from
$b$ by a number of valuation at least $m-\ord_\ell v_m>3m/4$.
Thus $b$ is rational, a contradiction. On the selected sequence
the annihilator of the graph consists of the displayed relations,
modulo $\ell^m$, on each copy. The signed pairing multiplies
both terms on the imaginary copy by the same sign. Since
$(B+R)/4>B$, Lemma~\ref{lem:marker} applies with $a=0$.
\end{proof}

\section{Hodge vectors and Galois-stable lines}\label{sec:shift}

The argument with a shifted marker comes from the proof of
\cite[Theorem~15.3, \S15.2]{Z}. That theorem treats path-geometric
systems at two. For smooth projective cohomology we use
the flag states and the arithmetic comparison of
\cite[\S5.1, Theorems~5.2 and~5.5]{M}. At an odd prime the argument
below requires the corresponding change of radix at a number field
point, including for Tate twists of arbitrary weight. The last
subsection, concerning a moving point, uses only the prime two.

\subsection{A test on adjacent intervals}

Fix a prime $\ell$. Work in the limiting order of \cite[\S5.1]{M}
at scales $k\to\infty$, passing to a nonprincipal ultrafilter on any
sequence of failures. A label digit $i$ has position
$i\log\ell/\log k$. We use half-open cuts at integral digits and
work on both real copies of every lattice. Write $P$ for the state
of $\one=\Q(0)$ on the $2s$ digits $[-s,s)_{\rm dig}$, where
\[
                     s=\lfloor\epsilon\log_\ell k\rfloor,
                     \qquad \epsilon>0 .
\]
The two copies of the wire are $\Z/\ell^{2s}\Z$. The lower half
of the labels corresponds on the wire to the subgroup of multiples
of $\ell^s$, and the upper half to the quotient by this subgroup.
The lower residue of $P$ is cold and the upper one is hot.

\begin{lemma}\label{lem:subtract}
Let $Y$ be a state on the same number of digits of a lattice of
fixed rank, with cold lower residue. Two arrows $P\to Y$ given
on both copies by columns $v$ and $w$ cannot satisfy
$\ord_\ell(w-v)=s$, where the valuation is the minimum over
coordinates.
\end{lemma}
\begin{proof}
Subtract the arrows. The resulting map kills the lower subgroup
of the source and has image in the lower subgroup of the target.
The quotient and subgroup rules therefore give an arrow from the
hot upper quotient to the cold lower subgroup. This map is
injective, since some entry of $(w-v)/\ell^s$ is a unit.
Pushforward by an injection preserves size by
\cite[Lemma~5.1]{M}. Here the source has size
$\lim 2s\log\ell/\log k=2\epsilon$, and the target has size zero.
\end{proof}

We explain how to obtain the two arrows. Make the fixed extension
of the number field required by \cite[Theorem~5.5]{M} for the systems
in use, including the unit. Enlarge it to a field $E$ over which
the lattice on the rank $n$ target is stable and the action is
trivial modulo $\ell^a$, with $a=2$ for $\ell=2$ and $a=1$ otherwise.
Write $\Gamma$ for the resulting image. For a primitive integral
column $v$, mark its reduction modulo $\ell^{2s}$. Any translate
$gv$ of this marking and the original marking give packets of
embeddings over $E$ of absolute mass at least
\[
                   \delta_0=[E:\Q]^{-1}\ell^{-2sn}.
\]
Indeed the orbit has at most $\ell^{2sn}$ elements. Use a finite
Galois extension carrying the level data and take all lifts of the
packets when adjoining further data. Fix $2n\epsilon<1/2$.
The point has bounded height $h$, so
$(1+h+\log k)/\delta_0\le k^{1/2}$ for large $k$. We may use
$\alpha=1/2$ and $3/4<\beta_-<\beta_+<1$ in the comparison.

The condition that a specified wire map $f:P\to Y$ be an arrow
is the equality
\[
                     \size(Y\vee f_!P)=\size Y .
\]
These are two permitted finite measurements. If the target is
obtained by residues, we require the intervening subgroups and
quotients to transport as well. Both measurements use the same
selected embeddings. Thus an arrow for $v$ at the first embedding
gives an arrow for $gv$ at the second. When the original arrow
for $v$ holds for every choice of grid at the marked point, we
can use it again at the second embedding and subtract there.
All embeddings under consideration induce the fixed embedding
of $E$.

For later use, if $g\in\Gamma$ and
$r=\ord_\ell((g-1)v)<\infty$, then
\begin{equation}\label{eq:liftval}
              \ord_\ell((g^{\ell^b}-1)v)=r+b\qquad (b\ge0).
\end{equation}
In fact, writing $g=1+\ell^a A$, the sum
$1+g+\cdots+g^{\ell-1}$ is $\ell$ times a matrix congruent to
the identity modulo $\ell$. In the expansion the coefficient of
$(\ell^a A)^i$ is $\binom{\ell}{i+1}$. The last term has
$a(\ell-1)\ge2$, which also explains the use of level four
at two. Iteration proves \eqref{eq:liftval}.

\subsection{At a number field point}

At a number field point let $V$ be pure of weight $w$, formed from smooth projective
cohomology and Tate lines by tensor products, duals, direct sums
of equal weight and compatible direct summands. All comparisons
on such a system use its geometric presentation. In particular a
line we test need only be a rational Betti line.

\begin{proposition}\label{prop:line}
Suppose $L\subset V_B$ is a rational line and
$L\otimes\Q_\ell$ is stable under an open subgroup of the
absolute Galois group. Then $w$ is even and $L$ is a Hodge
substructure of type $(w/2,w/2)$. The action on
$L(w/2)\otimes\Q_\ell$ is trivial after a finite extension.
\end{proposition}

\begin{proof}
Let $F$ denote the Hodge filtration in Betti coordinates and put
$j=\max\{i:L_\C\subset F^i V_\C\}$. Work in $U=V(j)$ with
$L'=L(j)$, choosing a rational Tate basis. Now the weight is
$m=w-2j$ and the induced filtration on $L'_\C$ jumps at zero.
Take a primitive generator $v$ of the intersection of $L'$ with
the lattice $\Lambda$ of $U$. Use the preceding choice of $E$ for
$U$, also ensuring that $L'\otimes\Q_\ell$ is stable. Its saturated
lattice $\Z_\ell v$ is then stable.

On a sufficiently large fixed band take the subgroup residue of
$L_H(U)$ along the reduction of $\Z_\ell v$ on both copies.
By \cite[Theorem~5.2(4)]{M} this gives the state of the line with
weight $m$ and both flags concentrated at zero. Indeed $v$ is fixed
in the Betti marking, and a fixed complex frame can be adapted to
the Hodge flag and the line. In moving coordinates the weight
change is scalar on $U$, so the same subspaces admit a fixed
adapted frame in those coordinates. This verifies both conditioning
hypotheses without assuming that the line is Hodge.

Put $d$ equal to the nearest integer to $(m/2)\log_\ell k$.
Grade the line residue to the $2s$ digits $[d-s,d+s)_{\rm dig}$, included
in the wide band from the outset. Call the result $Y$.
By \cite[Theorem~5.2(1), lines 5549--5559]{M} this shifted marker is at
vanishing signal distance from the reading of the upper $s$
digits, with at most a bounded rounding error in the cut.
The same statement holds for $P$ on $[-s,s)_{\rm dig}$. Thus the map
\[
 \frac{\ell^{-s}\Z_\ell}{\ell^s\Z_\ell}
       \longrightarrow
 \frac{\ell^{-d-s}\Z_\ell v}{\ell^{-d+s}\Z_\ell v},
 \qquad \ell^{-s}u\longmapsto\ell^{-d-s}u v
\]
on both copies is an arrow $P\to Y$ at every selected grid.
The lower half of $Y$ is cold.

The wide-band subgroup is canonical under the arithmetic action
because the saturated line is stable. All cuts are characteristic
subquotients of this subgroup. The displayed map on the resulting
short band uses only $v\bmod\ell^{2s}$, as one sees by multiplying
the source and target representatives by $\ell^s$ and $\ell^{d+s}$
respectively. Thus the packet estimate above applies independently
of $d$ and of the width of the first band. This order of the
residue and the cuts is essential.

If some $g\in\Gamma$ moves $v$, use \eqref{eq:liftval} to choose
a power $g_k$ with $\ord_\ell((g_k-1)v)=s$ for every sufficiently
large $k$. Transport gives the arrow for $g_kv$ at the second
embedding. There the original arrow for $v$ holds as well.
In the rank-one target coordinates the difference still has
valuation $s$ by primitivity. Lemma~\ref{lem:subtract} gives a
contradiction. Hence $\Gamma$ fixes $v$.

At a good finite place of $E$ away from $\ell$ of residue
cardinality $q$, the eigenvalues of geometric Frobenius on $U$
have complex absolute value $q^{m/2}$ by purity \cite{Weil}
and the tensor and twist conventions. One eigenvalue is $1$,
so $m=0$. Thus $w=2j$. The rational line is in $F^j$ and in
$\overline{F^j}$, whose intersection in weight $2j$ is precisely
the $(j,j)$ summand. This proves all assertions.
\end{proof}

\begin{proposition}\label{prop:mtforward}
For $V$ of weight zero as above, any rational vector of type
$(0,0)$ is fixed in the $\ell$-adic realization over a finite
extension.
\end{proposition}
\begin{proof}
After scaling, take the vector $v$ integral and primitive, the
zero case being immediate. On $[-s,s)_{\rm dig}$ use $Y=L_H(V)$ directly.
Its lower half is cold by the standard profile of
\cite[Theorem~5.5]{M}. The map $1\mapsto v$ preserves weights
and both flags, so is an arrow by \cite[Theorem~5.2(3)]{M}.
If any $g\in\Gamma$ moved $v$, \eqref{eq:liftval} and transport
would again give two arrows differing at valuation $s$, contrary
to Lemma~\ref{lem:subtract}. Here no arithmetic stability of the
line was needed.
\end{proof}

\subsection{A moving Hodge vector at two}

For the passage to a complex point, the arithmetic image can vary
with the scale. The subtraction test gives a congruence, and the
index estimate upgrades it to exact fixation.

\begin{proposition}\label{prop:mtmoving}
Let $x$ be a complex point generic over $\Qbar$ on a smooth
irreducible base of positive dimension, and let $V$ be a pure
weight-zero system from a smooth projective family with a Tate
twist. Suppose that $e$ is an integral Betti vector of type
$(0,0)$ at $x$. In the local marking at $x$, the arithmetic images
$\Gamma_k$ of the lifted components of \cite[\S4]{M}, with the
fixed spreading specified below, fix $e$ for all large $k$.
\end{proposition}
\begin{proof}
Use $U=\one\oplus V$ of rank $n$ and $v=(1,e)$. On a smooth
affine open use a transcendental affine coordinate at $x$ for
the approximation. Make a common fixed spreading for the Hodge
comparison of $U$, the unit and a Tate twist of $U^\vee$ with
nonnegative Hodge indices, as in \cite[Theorem~6.1]{M}.
Include a full level-four marking before forming the images on
the lifted components $Z'_k$ over the fields of \cite[\S4.2]{M}.
Let $\Lambda$ be the Betti lattice of $U$ in the fixed chart.
Form $\Gamma_k$ before taking the marking cover below, and take
all lifts of the packets on enlarging the instruction field.

Use the fine sheet of \cite[\S4.1]{M}. There is a fixed
$\alpha_0<1$ such that, for each translate of $v\bmod 2^{2s}$,
the original packet and the translated packet of
\cite[Lemma~4.2]{M} have least absolute mass $\delta$ satisfying
\[
        (1+h+\log k)/\delta\le 2^{2sn}k^{\alpha_0}.
\]
Indeed the connected cover marking this column has degree at
most $2^{2sn}$. Take $\alpha_0<\alpha<1$ with $\alpha>0$ and
$0<2n\epsilon<\alpha-\alpha_0$, now with
$s=\lfloor\epsilon\log_2 k\rfloor$. The packet hypothesis holds
with this $\alpha$ and any
$\max\{7/10,(1+\alpha)/2\}<\beta_-<\beta_+<1$.
The points in the packets have distance $o(e^{-Ck})$ from $x$
for every fixed $C$. Holomorphic variation in the flat chart and
the stability of \cite[Theorem~5.2(2)]{M} therefore allow both
flags to be replaced by their values at $x$.

If any $g\in\Gamma_k$ has $\ord_2((g-1)v)\le s$ along a
subsequence, \eqref{eq:liftval} gives a power with valuation
exactly $s$. Apply the argument of Proposition~\ref{prop:mtforward}
to these two packets on that subsequence. The original arrow is
available at the second embedding because the flags there can
again be evaluated at $x$. The same contradiction proves that
all translates are congruent to $v$ modulo $2^s$ for large $k$.

Finally put
\[
   A_k=\sum_{g\in\Gamma_k}\Z_2 gv,\qquad
   D_k=(A_k\otimes\Q_2)\cap(\Lambda\otimes\Z_2).
\]
The index $[D_k:A_k]$ is $k^{o(1)}$ by \cite[Theorem~6.1]{M}
applied to the fixed column $v$. Saturation gives
$A_k\subset\Z_2v+2^s D_k$. Completing $v$ to a basis of $D_k$
gives $[D_k:A_k]\ge 2^{s(\operatorname{rank}D_k-1)}$.
Consequently the rank is one for large $k$. Every translate has
first coordinate one, so every translate equals $v$.
\end{proof}

\section{Hodge loci and specialization to algebraic points}\label{sec:loci}

Let $S$ be smooth, irreducible and quasi-projective over $\Qbar$,
and let $f:\mathcal X\to S$ be smooth projective. Write
$\mathbb V=R^{2p}f_*\Q(p)$ for the Betti variation and use the
integral lattice modulo torsion. We say that $x\in S(\C)$ is
generic over $\Qbar$ if it belongs to no proper closed subset
defined over $\Qbar$. We use the dyadic case of the preceding
section throughout this section.

\begin{lemma}[Nonisolation]\label{lem:noniso}
Suppose $\dim S>0$, $x$ is generic over $\Qbar$, and $e$ is
Hodge at $x$. The germ at $x$ where the local flat extension of
$e$ remains Hodge has positive dimension.
\end{lemma}

\begin{proof}
Scale $e$ to be integral. If the germ is isolated, choose a closed
coordinate ball $K$ about $x$ in a simply connected marking chart
with no other point of the Hodge locus of this vector. For a flat
polarization, for instance from the primitive decomposition with
a relative ample class, consider
\[
                     \Phi(y)=\sum_{r\ne0}\|e^{r,-r}(y)\|_y^2 .
\]
The Hodge components and their Hodge norms vary continuously.
The function vanishes at $x$ and has positive minimum on
$\partial K$.

The lifted components $Z'_k$ of Proposition~\ref{prop:mtmoving}
have points above $y_k\to x$ on the fine sheets and map
nonconstantly to $S$. The selected affine coordinate is
submersive there \cite[lines 1716--1722]{M}. On each such
component the vector extends to a global flat section. Indeed
the geometric monodromy fixes its dyadic realization, and the
Betti matrices are rational. The fixed part theorem
\cite[Corollary~4.1.2]{DII} makes the invariant space a constant
polarized Hodge substructure. Thus the sum above for the global
section is constant on that component.

Through the marked point choose a curve on $Z'_k$ whose image
in $S$ is nonconstant, by taking hyperplane cuts transverse to
the chosen coordinate. Its image leaves $K$. Otherwise on the
normalization the bounded holomorphic coordinate functions
would extend through the finitely many points of a smooth
completion and hence be constant. Follow a path from the marked
point to the first intersection with $\partial K$. Until then
the image stays in the marking chart, where the global section
is the prescribed local vector. At this intersection the value
of $\Phi$ is $\Phi(y_k)\to0$, contradicting the positive minimum.
\end{proof}

\begin{proposition}[Images of components]\label{prop:images}
Let $Q$ be a polarization rescaled to be integral. For $N\ge0$
consider the space of pairs
\[
 S^{(N)}=\{(y,u)\mid y\in S(\C),\ u\in\mathbb V_{\Z,y},\
         u\text{ of type }(0,0),\ Q(u,u)\le N\}.
\]
The image in $S_\C$ of every irreducible component of
$S^{(N)}_{\rm red}$ is defined over $\Qbar$.
\end{proposition}

\begin{proof}
By \cite[Theorem~1.1]{CDK} this space is algebraic and finite
over $S_\C$. In a local flat marking it is a disjoint union of
closed analytic loci of individual classes. For an irreducible
component $C$ of the reduced space, put $Y=\operatorname{im}C$
and $d=\dim C=\dim Y$. Work on an affine open of $S$ over $\Qbar$
meeting $Y$. Choose a smooth point of $C$ away from the other
components there. In a neighbourhood of this point the projection
identifies $C$ analytically with the germ for a single marked
class. Thus $d$ coordinates of an affine embedding over $\Qbar$
restrict to local holomorphic coordinates on $C$.

Write $t$ for this tuple. Shrink the patch inside the smooth
locus of $C$, away from all other components, so that $t$ maps
it biholomorphically to a ball in $\C^d$. For every
$a\in\Qbar^d$ in that ball, the corresponding image $z$ in $S$
is an isolated Hodge point for the marked class on the slice
$t=a$. If $z$ were transcendental, its $\Qbar$-Zariski closure
in that slice would have positive dimension. The point $z$
is generic over $\Qbar$ on its closure, and in particular lies
in its smooth open. Restricting the family to that smooth open
contradicts Lemma~\ref{lem:noniso}. This includes $d=0$, using
the empty tuple and the original affine open.

The algebraic tuples are analytically dense in the ball. The
resulting algebraic points of $Y$ are Zariski dense, since
the patch is Zariski dense in $C$. In every bounded degree the
equations of $Y$ on the affine open are kernels of evaluations at
these algebraic points. A finite set of evaluations suffices in
each degree by finite dimensionality. These kernels descend to
$\Qbar$, and taking the closure gives the assertion on $S$.
\end{proof}

\begin{corollary}[A common specialization]\label{cor:spread}
Let $x$ be generic over $\Qbar$ and let $e$ be Hodge at $x$.
On a connected finite \'etale cover of $S_\C$ with a chosen lift
of $x$, the class $e$ extends to a global flat Hodge section.
In particular every translate on the universal cover is Hodge,
the geometric monodromy orbit is finite, and the section can be
evaluated above an algebraic point of $S$.
\end{corollary}

\begin{proof}
After scaling take a reduced component through $(x,e)$ with
$N\ge Q(e,e)$. Its image is $S_\C$ by
Proposition~\ref{prop:images} and genericity. At each point of
this component its local dimension is $\dim S$ by finiteness
and dominance. The reduced germ embeds as a closed analytic
subgerm of the smooth base by the local description in \cite{CDK}.
It must be the entire base germ. The resulting finite, surjective
local isomorphism is \'etale. The component carries the
tautological flat section. Its projection meets every fibre,
including those above $S(\Qbar)$. Lifting paths shows all the
remaining assertions. Divide by the initial scaling factor.
For finitely many classes take a connected component of the
fibre product through their chosen lifts.
\end{proof}

\section{Algebraicity of the de Rham coordinates}\label{sec:coord}

The algebraicity conclusion also appears after the proof of
\cite[Theorem~15.5]{Z}. We give a version using two lifts tending
to the same point, so the fixed-centre hypothesis of
\cite[Theorem~5.5]{M} applies directly.

\begin{proposition}\label{prop:coord}
Let $X$ be smooth and projective over a number field in $\C$, and put
$V=H^{2p}(X)(p)$. Let $e\in V_B$ be a rational Hodge vector whose
$2$-adic realization is fixed by the absolute Galois group of a finite
extension of the field of definition. Then the Betti to de Rham
comparison $c$ satisfies $c(e)\in V_{\dR}(\Qbar)$.
\end{proposition}

\begin{proof}
Fix an algebraic linear coordinate $\lambda$ on $V_{\dR}$ and suppose
that $x=\lambda(c(e))$ is transcendental. We work with the constant
system $U=\mathbf{1}\oplus V$ on the affine line with coordinate $z$.
Choose a Betti lattice in $V$ containing $e$, enlarging the field
to preserve its dyadic completion if necessary. Put $q=(1,e)$,
a primitive vector in the direct sum lattice. Its span has Hodge
type $(0,0)$. Use the following active de Rham filtration on $U$,
with the ordinary Hodge filtration in the dormant position,
\[
 F^0_z=U_{\dR},\qquad
 F^1_z=\{(t,v)\mid \lambda(v)-zt=0\},\qquad F^2_z=0 .
\]
Extend by the full space below and by zero above. This is transverse
since the only varying step has the full bundle as its predecessor.
In Betti coordinates the functional defining the hyperplane takes
the value $x-z$ on $q$.

The point $x$ is generic over $\Qbar$, so we may take the fixed
spreading required by \cite[Theorem~5.5]{M}. Denote the resulting
cover of an open subset of the line by $T$, and fix the lift of
$x$. Take a number field $E$ containing $i$ and all fixed data,
large enough that the Galois group over $E$ fixes $q$ at every
dyadic level. We may take the geometrically connected component
of the cover containing the lift. We construct two packets over
this same embedding of $E$, converging to the chosen lift at
different rates.

\paragraph{Reflection of the approximation disk.}
Apply \cite[Proposition~2.1 and Lemma~2.4]{M} to the single
coordinate $x$. Along a sequence of dyadic $K$ we obtain a fixed
$0<\xi<1$ for which the polynomial bound of Lemma~2.4 holds on
$|z-x|\le e^{-2K}$. Write $n=\lfloor\log K\rfloor$ and choose
$a_K\in n^{-1}\Z[i]$ with
$1/n\le |a_K-x|\le 4/n$. Put
\[
 w=(z-a_K)^2,\qquad w_K=(x-a_K)^2 .
\]
The same polynomial bound holds about the moving center $w_K$
with exponent $\xi/2$. Indeed, suppose a nonzero $P\in\Z[w]$
of degree at most $D$, with $D\ge1$, satisfies
\[
 \log\|P\|_{\mathrm c}\le D K^{\xi/2},\qquad
 \log\sup_{|w-w_K|\le e^{-2K}}|P(w)|
      \le -D K^{1-\xi/2},
\]
where the coefficient norm is the maximum absolute value.
Form $L(Z)=n^{2D}P((Z-a_K)^2)$ and write $L^*$ for its
coefficientwise conjugate. Then $LL^*$ is a nonzero integer
polynomial of degree at most $4D$. The map $z\mapsto w$ carries
the disk about $x$ into the indicated disk about $w_K$ since
$2|x-a_K|+e^{-2K}<1$. Thus on the former disk
\[
 \log\sup |LL^*|
 \le -D K^{1-\xi/2}+O\bigl(D(K^{\xi/2}+\log n)\bigr).
\]
Here the error accounts for clearing denominators and bounding
$L^*$ by its coefficients on a bounded disk. The log coefficient
norm of $LL^*$ is also $O(D(K^{\xi/2}+\log n))$, by the binomial
formula and boundedness of $a_K$. These estimates contradict
Lemma~2.4 at $x$ with degree bound $4D$, uniformly in $D$.

We can now use the proof of \cite[Lemma~2.6 and Remark~2.7]{M}
with center $w_K$. In the concentration argument the center enters
only through the polynomial bound just proved and the upper bound
for $\log(1+|w|^2)$ on the disk. Both are uniform. The prescribed
lifts argument chooses the height approximation separately at each
scale, with no uniformity in the cover required. Apply it to the
map from $T$ given by $w$, of fixed degree $d=2\deg(T/\mathbb A^1_z)$.
Over $|w-w_K|<e^{-K}$ take the inverse branches of the square
centered at $x$ and at $2a_K-x$, followed by the same local lift
to $T$. Both are defined for large $K$ since $|w_K|\ge n^{-2}$.
For one closed point $b$ of $T$ this gives two packets of embeddings
of $E(b)$ over $E$ with least absolute mass $\delta$ such that
\[
 1+h(w(b))\le K^{1-\theta}\rho,\qquad
 \delta\ge \frac{\rho}{4d[E:\Q]}
\]
for some fixed $0<\theta<\xi/2$ and $0<\rho\le1$ depending on $K$.
The images of $z(b)$ differ from the two respective centers by
$O(ne^{-K})$. Since $h(a_K)=O(\log n)$ and the lift uses a fixed
finite map over an open set, the elementary height bounds for
algebraic functions give
$h(b)=O(1+h(w(b))+\log n)$ in the fixed affine coordinates.
It follows that
\[
 \frac{1+h(b)+\log K}{\delta}=O(K^{1-\theta}\log K).
\]
Choose $1-\theta<\mu<1$ and $k=\lceil K^\mu\rceil$. This verifies
the packet inequality of \cite[Theorem~5.5]{M} with any exponent
strictly between $(1-\theta)/\mu$ and $1$ and admissible
specialization exponents as there.

\paragraph{Measuring the fixed line.}
On a sufficiently large band $[-R,R]$ prescribe the size of the
subgroup residue along $\Z q$, using both real copies. Its finite
instructions agree under transport because the dyadic vector is
fixed over $E$. In the first packet the active flag can be replaced
by the flag at $x$ by \cite[Theorem~5.2(2)]{M}, since
$ne^{-K}=o(e^{-Ck})$ for every fixed $C$. The line then has
active index $1$ and dormant index $0$. Both adapted frames can
be fixed. In the second packet $|x-z|\asymp 1/n$. A bounded
basis of the hyperplane with $q$ appended has inverse of norm
$O(n)$ if the hyperplane basis is orthonormal, by the displayed
functional on $q$. This is tempered since $n=k^{o(1)}$, and the
dormant frame remains fixed. Here the line has both indices zero.
By the residue and size formulas of \cite[Theorem~5.2(1),(4)]{M},
the two limiting sizes are $2R+2\eta$ and $2R$ respectively,
with $\eta$ bounded below by a positive constant. This contradicts
the equality supplied by \cite[Theorem~5.5]{M}. Applying the
argument to each coordinate in an algebraic basis proves the claim.
\end{proof}

\section{Comparing two embeddings in a single family}\label{sec:places}

The comparison in \cite[Theorem~5.5]{M} fixes one embedding of
the coefficient field of the spread. There is a distinction in
\cite[Theorem~10.1]{M} between the field of the variations and
the field of the instructions on finite groups. We exploit it to
apply that theorem with a single fixed base point. The use of one
column and a distinguished de Rham line is inspired by the last
section of \cite{GK}.

First we realize the desired line by operations whose central maps
exist at all embeddings. We then insert the conjugate inputs into
one variation over $\Q(\mathrm i)$. The arithmetic instructions
select a particular summand. The actual measurements compared in
the proof are thus at the same point of the same chart.

\subsection{A construction with finitely many Taylor coefficients}
The following is a special case of the generation argument in
\cite[\S8.3]{M} with an explicit restriction on the maps.
The advantage of a finite construction is that its conjugate can be
computed by algebraic operations. It is unnecessary to transport a
basis of complex periods.

\begin{lemma}\label{lem:jet}
Let $X=\one\oplus H^{2p}(Y)(p)$ with $Y$ smooth projective over
$\Qbar$ and let $D\subset X_{\dR}$ be a line over $\Qbar$.
There is a single finite diagram of the kind in \cite[\S8.3]{M}
which gives the filtration $F^0=D$, $F^{-1}=X_{\dR}$, $F^1=0$
at the centre. All its maps of central systems admit compatible
realizations at every conjugate embedding. There the same diagram
produces the conjugate filtration.
\end{lemma}

\begin{proof}
Use $A=\Qbar[[s]]$, $L=\Qbar((s))$ and write $E_A$ for the
extension of a central de Rham space to $A$. A seed flag is a
Hodge flag transported back to $s=0$ along an algebraic arc in
horizontal coordinates, then extended to $L$. Allowed operations
are direct sums and induced flags on compatible central subobjects
and quotients. Specialization of a step $W\subset E_L$ means
taking the image of $W\cap E_A$ in $E_A/sE_A$. Further compatible
subquotients may be taken at the centre.

\paragraph{Geometric input.}
Use the moving-section lemma of \cite[\S8.2, lines 4258--4285]{M}
for $X$, and at an algebraic centre $t_0$ write
\[
 0\longrightarrow H\longrightarrow E\xrightarrow{\pi}V
    \longrightarrow0,\qquad
 P_*\subset V,\qquad \rho:P_*\twoheadrightarrow X .
\]
Here $V$ is constant in the auxiliary parameter $t$.
Choose the twist $i$ large enough that $F^{1-i}X_{\dR}=X_{\dR}$.
These systems can be supplied with all the Betti realizations.
The affine presentation in \cite[lines 3495--3584]{M} uses
geometric pullbacks, the relative exact sequence, K\"unneth
and inverses on images. The surjection from $V$ to the cohomology
of the affine open in \cite[lines 4103--4136]{M} is restriction.
Take the inverse image of the presenting subobject under that
map to get $P_*$. The maps exist on all conjugate models.
The same is true of the cusp chains by proper specialization,
ambient projection and duality \cite[lines 3929--4026]{M}.

Fix $0\ne v\in D$. Strictness at the first embedding gives a lift
$u\in F^{1-i}V_{\dR}\cap P_{*,\dR}$ with $\rho u=v$.
This is a consistent linear system over $\Qbar$. Choose an
algebraic lift $e_1\in E_{\dR}$ of $u$ and complete it to an
algebraic basis $e_1,\ldots,e_d$. These basis vectors only
index variables and supply scalar coefficients in the proof.

\paragraph{A finite detection system.}
Write $F_b$ for the seed flags on $E_L$ for arcs $t_0+bs$
with rational direction $b$, lifted through the chosen centre.
Every $L$-linear endomorphism $T$ preserving $H_L$ and all these
flags satisfies
\begin{equation}\label{eq:detect}
                         \pi T e_1\in Lu .
\end{equation}
Indeed, after clearing a power of $s$, write $T=\sum_{n\ge0}T_ns^n$.
In flat coordinates at the first embedding the preservation of
the varying flag is a holomorphic system of linear equations
$B(t-t_0)T=0$ on the entries of a matrix. Writing $B_j$ for its
homogeneous Taylor terms, preservation on the arcs implies
$\sum_{j+n=l} B_j(b)T_n=0$ for every $l$ and every rational $b$.
The terms have distinct degrees in $b$, so each is identically
zero. Thus every $T_n$ preserves the filtration throughout a
ball and preserves $H$. The moving-section lemma with loss zero
makes its action on $F^{1-i}V$ scalar. This proves \eqref{eq:detect}.

By finite dimensionality of $\operatorname{End}_L(E_L)$ finitely
many directions suffice. For each selected step $W$ and for
$H_L$, choose an $A$-basis of $W_A=W\cap E_A$. This is a direct
summand over the discrete valuation ring $A$. Testing that $T$
maps each basis vector into $W_A$ gives a finite matrix of equations
$\mathcal R(T)=0$ over $A$, using rows of the free quotient.
In a fixed algebraic basis of $V_{\dR}/\Qbar u$, each row
of $\pi T e_1\bmod Lu$ annihilates $\ker\mathcal R_L$
and so is an $L$-linear combination of the rows of $\mathcal R$.
Choose $M\ge1$ such that multiplication by $s^{M-1}$ clears
all those denominators. For integral columns of $T$ this gives
\begin{equation}\label{eq:precision}
   \mathcal R(T)\equiv0\pmod{s^M}
        \quad\Longrightarrow\quad \pi T(0)e_1\in\Qbar u .
\end{equation}

\paragraph{Realizing the congruences in \eqref{eq:precision}.}
For $a\in A$ take the degree-$M$ truncation $w_a(s)$ of
$\exp(a(s)\log(1+s))-1$. The Kummer construction in
\cite[lines 4482--4537]{M}, with endpoints
$\zeta(1+w_a(s))$ and $\zeta(1+s)$ at a good nontrivial root
of unity $\zeta$, supplies the scalar graph of
\[
        b_a(s)=\frac{\log(1+w_a(s))}{\log(1+s)}
                       \equiv a(s)\pmod {s^M}.
\]
The splitting at $\zeta$ uses the power map, so is compatible
at every embedding. Also obtain
$h(s)=\log(1+s^{M+1})/\log(1+s)$, of valuation $M$.
Only finitely many coefficients of the $a$'s occur.
Use the one-step flags from \cite[lines 4538--4574]{M}.
Indeed the intersection of $F_b^{1-i}$ over all directions is
zero by the same separation of homogeneous terms and the first
assertion of the moving-section lemma. Step $-i$ is full.
A finite intersection suffices, and the Kummer shifts give every
one-step index. These intersections are obtained by restricting
direct sums to diagonals.
For example, tensoring the scalar graph with $E$ having its
only jump at $-1$ puts the graph of scalar multiplication on
$E$ at index zero. Tensor operations expand to tensor products
of seed inputs by the induced-filtration rule.

Take variables $y_j\in E_L$ for the columns $Te_j$. For every
basis vector $w=\sum a_je_j$ of a tested $W_A$ use a separate
variable $z_w\in E_L$ and require at step zero
\begin{equation}\label{eq:correction}
             \sum_j b_{a_j}(s)y_j+h(s)z_w\in W.
\end{equation}
For each summand introduce an output variable and constrain its
pair with the input variable at step zero by the scalar graph flag.
The addition maps and tuple projections are rational. Test
membership in a moving step by its shifted flag, and membership
in $H_L$ by vanishing in $E/H$, with the latter given its only
jump at $-1$. A direct sum of the tests restricted to the joint
graph of these compatible maps gives precisely the simultaneous
conditions \eqref{eq:correction} at step zero. We may restrict $y_1$ to
$\pi^{-1}P_*$ in the underlying system. Use a one-step flag at
zero on the tuple to cut off all positive steps.

Specialize the \emph{entire tuple} before projecting. Each integral
solution has $\mathcal R(T)\equiv0\bmod s^M$ by \eqref{eq:correction} and saturation,
so \eqref{eq:precision} implies $\rho\pi y_1(0)\in D$. Conversely $y_j=e_j$
is an integral solution with
$z_w=(w-\sum b_{a_j}e_j)/h$ and the corresponding integral graph
variables. It gives the value $v$. Hence after specialization the
projection $\rho\pi y_1$ has exactly $D$ at step zero.
Adding the one-step flag at $-1$ on the output by the sum map
fills every lower step.

In regular algebraic frames the Taylor coefficients of horizontal
transport are computed by recursion over a finite extension of the
field of the input data. All operations involving minors, including
saturation over $A$ and reduction to the centre, commute with
coefficient conjugation. For example a basis adapted to the
$s$-adic elementary divisors remains adapted since the orders of
nonzero minors are preserved. All terms actually used in the
diagram involve finitely many arcs and maps. The resulting step
at any other embedding is therefore precisely the conjugate line.
The auxiliary $T$ was a system of column variables throughout.
The geometric maps required at both places are exactly the maps
listed above and their sums, graphs and induced maps.
\end{proof}

\subsection{One family over the smaller field}

In this subsection $F=\Q(\mathrm i)$ denotes a field. We want to use
\cite[Theorem~10.1]{M} with a single complex chart. Its fixed field
governs the seed variations and the marked sections, whereas the
instructions for taking residues may be defined over a larger field.
We arrange that the choice of a conjugate occurs only in these
instructions.

\begin{lemma}\label{lem:induce}
Let $E/F$ be finite Galois, with group $G$. Let $C$ be a smooth
affine \'etale chart over $\mathbb A^1_{s,E}$ with an $E$-point $c$
above zero. Take a finite list of the one-variable blocks of
\cite[\S10.1]{M} over $C$. Assume the seed hypotheses at every
embedding over $F$, with one common finite list of arithmetic
vector sections over $E$ at the auxiliary section, compatible
through all levels. At each embedding their Betti realizations
must be integral Hodge vectors generating the rational fibre
under monodromy. No simultaneous arithmetic choice of covectors
is required. In each line put the distinguished puncture at
$0$ and the auxiliary section at $1$, and assume unipotent monodromy
at $0$. The other punctures are disjoint sections over $C$.

There is a common smooth affine \'etale chart over $\mathbb A^1_{s,F}$
with an $F$-point above zero, and for each block a block over this
chart satisfying the seed hypotheses of \cite[\S10.1]{M} over $F$,
with all punctures split. On the lifted arc its tangential fibre at
zero contains the original conjugate fibres as separate summands,
up to changes of local parameter. Consider a specified inertia-stable
flat chain $U_0\subset U_1$ in the source tangential system along
$C$ with a common arithmetic realization over $E$. Assume that in
every conjugate chart its Betti comparison gives rational
sub-mixed Hodge structures in the limit and that inertia acts
trivially on $U_1/U_0$. The new block recovers the original
filtered subquotient and its lattice at each embedding.
Selection of the summand and extraction of this
subquotient are arithmetic residue instructions at finite levels.
\end{lemma}

\begin{proof}
Make the fibre product over the same $s$-line of all the charts
$C^\tau$ for $\tau\in G$. Permutation of factors gives Galois descent
to $F$, effective since the product is affine. The tuple of points
$c^\tau$ descends to an $F$-point. The descended chart is \'etale
over the line, as can be checked over $E$. We work near this point,
shrinking over $F$ and taking further \'etale charts with a specified
$F$-point when necessary. Pull the conjugate blocks back using their
respective projections. We describe the construction for one block.
For a finite list take the fibre product of the resulting chart
refinements over the initial descended chart.

\paragraph{Separating the conjugates.}
Move the punctures of the original block by the fractional linear map
\[
             z\longmapsto \frac{a z}{1+(a-1)z},\qquad a\in E^\times ,
\]
and use the conjugate maps on the other blocks. Both $0$ and $1$
are fixed. Choose $a$ so that at the centre all punctures other than
$0$, including the images of the old infinities, are finite and
pairwise distinct across the entire list of conjugates. Indeed the
tuples $(\tau(a))_{\tau\in G}$ are Zariski dense in affine space over
$\Qbar$. In an $F$-basis of $E$ the tuple is an invertible linear
change of a tuple in $F^{[E:F]}$ by separability. Each point other
than $0,1$ moves nontrivially with its parameter, so the unwanted
coincidences are a finite union of proper closed conditions.
Include the new infinity among the punctures.

In the new coordinate twist the original block by the integral
rank-one sign local system of
\[
                    y^2=1-\frac{z(z-1)}{p(p-1)}
\]
and twist the conjugates accordingly. By the same density argument
one can choose $p\in E$ so that all the points
$\tau(p),1-\tau(p)$ are pairwise distinct and avoid the previous
punctures and $0,1$ at the centre. Add them to the list of punctures.
All disjointness conditions persist after shrinking. This local
system is of type $(0,0)$ with the usual positive pairing and has
the arithmetic sign representation at two. The root $y=1$ gives
specified integral trivializations at both $0$ and $1$. In particular
the twist leaves the tangential data at $0$ unchanged. The sign
lattice uses the two choices of root as opposite generators, so
no division by two is needed.

On the complement of the union of the punctures form the direct sum
of these twisted conjugates. Arithmetically this is the finite
\'etale direct image along the base extension from $F$ to $E$ on
the descended chart. Over $E$ it decomposes into the summands
indexed by $G$, and descent permutes those summands. In the fixed
complex realization the variation is the polarized orthogonal
sum of the individual variations. For each auxiliary generating vector
take the sum of its conjugate vectors in the respective summands,
using the chosen roots. These are integral Hodge vectors, and their
arithmetic sections at every level descend to $F$. Pair the
vectors with the polarization at each complex realization to
obtain generating covectors, clearing fixed denominators. A
based loop around one of the new branch
points acts by minus the identity on just its own summand and by the
identity elsewhere. Subtracting its translate isolates twice the
corresponding vector. Removing additional ordinary points induces a
surjection on fundamental groups of the punctured lines, and a sign
twist only changes individual translates by signs. The orbits of
the sums therefore span the full rational fibre. The same argument
applies to the dual. This proves generation on the common chart.

\paragraph{Making the punctures into sections over $F$.}
So far their union descends, but its individual members may require
$E$. Let $D_s$ denote the finite punctures other than zero, using
$s$ as a local parameter on the chart, and put
$M_s=D_s\cup\{0,1\}$. We construct a finite map of lines over the
chart. Its branch values and the images of the punctures will be
split sections. The images of $0,1$ will be distinct unbranched
values disjoint from all other marked images.

Choose $d>|M_0|$ and a polynomial $g_0\in F[z]$ with
\[
                 g_0'(z)=d\prod_{j=1}^{d-1}(z-t_j)
\]
for distinct $t_j\in F$. Require that $g_0$ be injective on $M_0$,
that its finite critical values be distinct, and that none of these
values belong to $g_0(M_0)$. These are nonempty open conditions.
Indeed over $\Qbar$ the parametrization by the roots of the derivative
and the constant term covers all monic polynomials of degree $d$.
The polynomial $z^d-dz$ has distinct finite critical values. For
each marked point $x$, $(z-u)^d$ with $u\ne x$ has $g_0(x)$
unbranched, and general $u$ separates the images of any two given
points. Density of the $F$-tuples gives the required choice.

Interpolate the unique polynomial $h_s$ of degree less than $|M_0|$
with values
\[
                h_s(P_s)=g_0(P_0)-g_0(P_s),\qquad P_s\in M_s .
\]
The interpolation denominators are units near the centre.
The conditions are permuted by $G$, so the coefficients are regular
over the $F$-chart. Thus $g_s=g_0+h_s$ is monic of degree $d$ and
has the prescribed constant values on the marked sections.
The simple roots $t_j$ of $g_0'$ lift to sections of $g_s'=0$
after an \'etale refinement over $F$ with the specified rational
centre, by adjoining their ordered lifts. Write $v_j(s)$ for their
critical values. In particular $v_j(0)\in F$.

We need a fixed rational function $f$ over $F$ that sends
\[
       B=g_0(D_0)\cup\{\infty\}
\]
to $F$-rational points and has all branch values $F$-rational.
It must also send the protected set
\[
       R=\{g_0(0),g_0(1)\}\cup\{v_j(0):1\le j<d\}
\]
injectively to finite values disjoint from $f(B)$ and from all
branch values. Here $B$ is Galois stable and $R$ consists of
$F$-points outside $B$.

Start with the identity. At each step keep as the current bad set
the images of $B$ together with all branch values of the composite,
and keep the current images of $R$. If there are $b>0$ nonrational
bad values, let $P$ be the monic polynomial whose simple roots are
precisely these values. Postcompose by
\[
                         f_u(z)=\frac{P(z)}{(z-u)^b}
\]
with $u\in F$ general. All the nonrational bad values go to zero.
The pole $u$ has ramification index $b$, so Riemann--Hurwitz gives
at most $b-1$ further critical points counted with multiplicities.
Hence the number of nonrational bad values strictly decreases.
To see that the avoidance conditions are possible, fix a current
protected value $r$ and let $u$ tend to $r$. Its image tends to
infinity, whereas the images of all other marked values stay
bounded. The finite critical points other than the pole satisfy
$(z-u)P'(z)-bP(z)=0$ and stay away from $r$ because $P(r)\ne0$.
Their values remain bounded, also for roots tending to infinity,
where the function takes value one. Thus the prohibited equalities
are proper algebraic conditions on $u$. Avoiding them for the finite
list gives the induction and proves existence of $f$.

Postcompose $f\circ g_s$ by a fixed affine change over $F$ taking
the two distinguished images to $0,1$. Denote the resulting map
by $\phi_s$. Its critical values are among the constant images of
the branch values of $f$ and of $g_s(\infty)$, and the transformed
values $f(v_j(s))$. The former are rational and the latter are
sections over the refined $F$-chart. The images of $D_s$ are also
constant and rational. Merge repeated constant values, include
infinity and shrink again. By the avoidance at the centre the
resulting punctures, including zero, are disjoint sections and
avoid $1$. The fibres over $0,1$ are unramified, and no other
source puncture maps to either of them.

\paragraph{The new block and its cusp.}
Over the complement of the target punctures take the direct image
of the sum variation along $\phi_s$, restricting the source to the
inverse image of this complement. The map there is finite \'etale.
Locally the direct image is the orthogonal sum over the sheets,
with their integral lattices. It is a polarized variation of weight
zero, with the corresponding finite \'etale direct images of the
arithmetic level systems. Add ordinary target punctures over $F$
if needed for hyperbolicity. At $1$ use the auxiliary vectors and
covectors supported on the sheet $z=1$, a section over $F$.
The stabilizer of that sheet acts through the fundamental group
of the source with finitely many extra points removed, so its
translates span the entire summand there. The source is connected
on every line and the monodromy on sheets is transitive. This
proves generation for the direct image and its dual. The sections
and local systems vary over the smooth chart, so the generating
paths persist in a small common neighbourhood.

Near the target cusp the summand at $z=0$ is distinguished and all
other sheets are smooth there. The monodromy is therefore unipotent.
In the original line coordinate the inverse branch, including the
initial fractional linear change, has form
$z=\lambda(s)w+O(w^2)$ with $\lambda(s)\ne0$ for target parameter
$w$. In the untwisting formula of \cite[\S5.2d]{M} the limiting
filtration consequently changes by
$\exp((\log\lambda(s))/(2\pi\mathrm i)\,N)$, where $N$ is the
monodromy logarithm. Both spaces $U_i$ are $N$-stable.
The exponential preserves their complexifications and is the
identity on each weight grade, since $N$ lowers weight by two.
Their induced filtrations therefore still give mixed Hodge
structures, and $N U_1\subset U_0$ implies that the filtration
on $U_1/U_0$ is unchanged. The sheet and summand inclusions
are integral direct summands. Changes of the roots used to identify
Puiseux fibres act through inertia and hence trivially on this
subquotient.

At each finite level one may now extend the data field to specify
the component indexed by the identity in $G$, its chain on the
sheet $z=0$, and the desired arithmetic maps on the output.
Use saturated intersections and free quotient lattices. At an
embedding restricting to $\tau$ on $E$, these instructions select
the $\tau$-conjugate chain and maps. This is the finite instruction
convention of \cite[\S10.1]{M}. All embeddings above each prescribed
embedding of $E$ extend the same embedding of $F$ and give the same
point of the fixed chart. Taking all lifts preserves their absolute
packet masses $1/[E:\Q]$. The point height is fixed, so the packet
bound holds for every fixed $0<\alpha<1$ with admissible exponents.
\end{proof}

\subsection{The common arithmetic comparison}

\begin{lemma}\label{lem:places}
Let $K\supset\Q(\mathrm i)$ be a number field and $Y/K$ smooth
projective. Set $X=\one\oplus H^{2p}(Y)(p)$, using the split
lattice modulo torsion. Let $D\subset X_{\dR}$ be a $K$-line and
let $q$ be a primitive element of the completed lattice at two
fixed by $\operatorname{Gal}(\overline K/K)$.
For two embeddings $j:K\hookrightarrow\C$ agreeing on $\Q(\mathrm i)$,
write $c_j$ for Betti to de Rham comparison and $q_j$ for the column
in the completed Betti lattice. Take
\[
 F_j^1=0,\qquad F_j^0=c_j^{-1}(D\otimes_{K,j}\C),\qquad
 F_j^{-1}=X_{B,j}\otimes\C,\qquad G_j=F_{\Hdg}(X_{B,j}).
\]
On a fixed sufficiently large band let $H_j$ be generated by the
reduction of $q_j$ separately on the two real copies.
For any sequence of scales tending to infinity and any prescribed
nonprincipal ultrafilter, thermal data, grids and a common generic
limiting exponent can be chosen as in \cite[Theorems~5.2 and~5.5]{M}
so that the two subgroup residues
$L(X_{B,j},F_j;G_j)_{H_j}$ have equal size.
\end{lemma}

\begin{proof}
Let $F=\Q(\mathrm i)$, with the common embedding. Use the finite
diagram of Lemma~\ref{lem:jet}. Expand tensor products before taking
subquotients as in \cite[\S8.4]{M}. The needed geometric blocks are
those of \cite[Proposition~8.2]{M}. Their auxiliary generators are
differences of algebraic cycles or tensor products of these, with
duals obtained using the polarizations. The cycles are defined
over a common finite extension. Their classes give compatible
sections at every finite level, and their conjugates are again
classes of algebraic cycles. This verifies the simultaneous
condition in Lemma~\ref{lem:induce} without assuming the result
for the original vector. Generation on conjugate
models follows by comparison with geometric monodromy at two,
since the topological fundamental group has dense image in its
profinite completion \cite[lines 3912--3928]{M}. For a tensor
product use fractional linear changes fixing $0,1$ to separate
the other punctures of the factors, so their loops act separately.
One choice over $\Q$ avoids the finitely many forbidden coincidences.
Use the same argument for repeated factors.

Take a finite extension $E/F$, Galois and containing $K$, over which
the data, lifted centres and punctures used in this finite list are
defined. Use the fibre product of the arc charts over the same
$s$-line and shrink about the selected point. All conjugate models
meet the hypotheses of Lemma~\ref{lem:induce}. In particular the
geometric chain in each tangential fibre is preserved by inertia,
which acts trivially on the output. Use that lemma to replace the
list by blocks on one $F$-chart with an $F$-rational centre.
The fixed variation data for \cite[Theorem~10.1]{M} now consist
of these blocks over $F$, their marked sections and this centre.
In the notation of that theorem take $\mathcal B=\operatorname{Spec}F$.

\paragraph{Finite instructions.}
The two embeddings of $K$ can be extended to $E$. At each scale
include $E$ in the data field for the label instructions. Use
the two sets of all lifts of the specified embeddings of $E$.
Identical embeddings require only one packet. The completed column
is independent of further choices by the Galois hypothesis.
Take only the fixed centre over $s=0$ for $b_k$. The centre height
is bounded and the mass of each packet is $1/[E:\Q]$, so the
inequality (K1) of \cite[\S10.1]{M} holds for $\alpha=1/2$ and
$\beta_-=4/5,\ \beta_+=9/10$.

Specify the identity summand on the distinguished sheet by
the instructions of Lemma~\ref{lem:induce}. Take its chains
and the compatible central maps of Lemma~\ref{lem:jet} in
the arithmetic tangential fibres at $s=0$. Under each lift the
prescription selects that embedding's diagram. On the small $s$
disk use the same matrices in flat coordinates. The branch in
the cusp variable $w$ can vary since inertia acts trivially on
the output of each chain. Take saturated sublattices first,
then quotient lattices and reductions. As in \cite[\S8.4]{M}
use a fixed cleared isogeny for a prescribed commensurable
lattice, with the same clearing integer at both places.
In the final step take the subgroup on both copies prescribed
by the arithmetic column. These instructions are fixed before
choosing the embeddings within the packets.

\paragraph{The disk hypotheses.}
Choose the common grid ranges to include all intervening indices
and any fixed auxiliary flag indices used in the subsequent
calculation. First choose a sufficiently large band and then $C$
as in \cite[Theorem~5.4]{M}, using both diagrams. Set
$|w|=\exp(-Ck)$ and $|s|=t=\exp(-k^\beta)$.
The cusp extraction of that theorem applied to the selected
chain gives the Hodge state of the desired input at $s$.
Its dormant slot changes by $O(t)$ from the central Hodge flag.
Hence it can be replaced by the latter by
\cite[Theorem~5.2(2)]{M}. These statements are uniform in
the two phases and in the branches of $w$.

For each Laurent operation the active flag and the corresponding
subspace admit a common frame and inverse of norm $O(t^{-a})$
for some fixed $a$. Indeed the input flags in the central flat
coordinates are convergent germs. All steps and the intersections
needed for the frames are obtained by meromorphic row reduction.
After extraction in $w$ the connection on the $s$-arc has an
ordinary point at zero. In each complex embedding its horizontal
fundamental matrix with initial value $I$ is convergent on some
disk, by the analytic ODE theorem. Coefficientwise conjugation
preserves the recurrence. The formal bases in Lemma~\ref{lem:jet}
contribute only the finitely many coefficients used in the polynomial
Kummer arcs. The nonzero minors of the resulting meromorphic
matrices have finite order, so their inverses grow at most
polynomially in $1/t$. Saturation over the discrete valuation
ring of convergent germs extends the flags holomorphically across
zero. Completion preserves this computation by elementary divisors,
giving exactly the specified specialization. On a smaller closed
disk the flags lie in compact subsets of their respective flag
charts with uniformly bounded first derivatives.
The dormant frames are supplied by the central
mixed Hodge structures and their functorial splitting in moving
coordinates \cite[\S5.2]{M}. The residue rule therefore applies
to every Laurent operation. The extended flags are transverse
by horizontality of the central maps and extension across zero.

By \cite[Theorem~5.3]{M}, along a sequence of generic limiting
exponent the resulting flags have interpolating disks on
$|s|\le e^{-4k^\beta/5}$, with vanishing error in the macroscopic
metric. On $|s|\le e^{-C'k}$ the active flags move by $O(e^{-C'k})$,
so choosing $C'$ above the stability threshold gives the required
vanishing oscillation. Take the product of the disks. At the
centre take the remaining projections, truncations and subgroup
test. The frames here are fixed in each chart. By transitivity
of residues, the operations before and after specialization
are each a single residue on a product, as allowed in
\cite[lines 6412--6426]{M}. In particular the final label factor
can be a subquotient $B_0/A_0$ of a label group $L_0$. Its length
is the length of $L_0/A_0$ less that of $L_0/B_0$, so both
quotient readings are included in a common selection.

\paragraph{Order of choices.}
Apply \cite[Theorem~10.1]{M} to the list using an enumeration
of a countable dense set of rational exponents in $(4/5,9/10)$.
The centre, charts and auxiliary generators are the same for
both packets over the same embedding of $F$. The theorem retains
prefixes of lengths tending to infinity. Form the grids with
its choices and take a limit exponent outside the union of the
countably many exceptional values for both. The nearest exponents
in the retained prefixes converge to that exponent. Along this
sequence the disk conditions just checked hold in both packets.
The conclusion of the theorem equates the lengths of the required
residues. The identical cap normalization gives equality of sizes.
\end{proof}

\section{Absolute Hodge classes}\label{sec:equality}

\subsection{The calculation at a number field point}
\begin{proposition}\label{prop:number}
Theorem~\ref{thm:AH} holds for $X$ defined over a number field,
under the comparison hypotheses of Section~\ref{sec:inputs}.
\end{proposition}

\begin{proof}
Fix a prime $\ell$. For $\ell=2$ use Lemma~\ref{lem:places}
directly. For an odd prime use its version in
Proposition~\ref{prop:odd}. Choose $e$ integral and put $q=(1,e)$
in $U=\one\oplus V$. By Proposition~\ref{prop:mtforward} at two
and Proposition~\ref{prop:coord}, $c(q)=(1,c_X(e))$ has algebraic
coordinates. Apply Proposition~\ref{prop:mtforward} at the chosen
prime and take a number field $K$ containing $\mathrm i$ and the
data above such that $q$ is arithmetically fixed at $\ell$.
The field can depend on $\ell$.

Write $D=Kc(q)$ and first suppose $\sigma(\mathrm i)=\mathrm i$.
Apply the comparison to the inclusion of $K$ and its embedding
by $\sigma$. Let $q'=(1,e')$ be the transported column in the
completed lattice. Let $X'$ be the state of $U^\sigma$ with active
line $\sigma_{\dR}D$ at index zero, full space at $-1$, and
dormant Hodge filtration. Let $H'$ be the subgroup generated by
$q'$ on both real copies. Fix $a\ge0$ bounding the Hodge indices
above at both embeddings and include $a$ in the auxiliary flag
ranges before choosing a band.

At the first embedding both filtration indices on $\Q q$ are zero.
The fixed-line residue calculation and the comparison give, on
each sufficiently large band $[-B,R]$,
\begin{equation}\label{eq:line-size}
                             \size(X'_{H'})=2R .
\end{equation}
The selected grids may depend on the band. All reductions of $q'$
come from one vector because $q$ is fixed over $K$.

\paragraph{Rationality.}
Take $B>2a+1$ sufficiently large and then $R>3B$ sufficiently
large. If a coordinate $b$ of $e'$ is irrational, choose the
sequence of Corollary~\ref{cor:irr}. Project to the first
coordinate and this coordinate of $e'$. Give the two-dimensional
target weight zero and both flags concentrated at index $a$.
Write $Y$ for its state. The projection respects both flags
and carries $H'$ isomorphically onto the graph $\Delta_b$.
Thus $X'_{H'}\to Y_{\Delta_b}$ is an arrow and
$\size Y_{\Delta_b}\ge2R$. The identity gives $P\otimes P\le Y$.
The graph test and monotonicity of quotient residues imply that
$Y/\Delta_b$ is hot, of size $2(B+R)$. Hence
\[
             4R+4a=\size Y\ge2R+2(B+R),
\]
contrary to $B>2a$. Thus $q'$ is rational.

\paragraph{Incidence with the line.}
The first coordinate one implies that $\Z_\ell q'$ is the
saturated lattice of the rational line. We may now take a band
large enough for the fixed adapted frames of this line. Its
dormant index $j$ is at most zero since a nonzero real vector
of weight zero cannot belong to $F_{\Hdg}^1$. If $q'$ misses
the active line, its active index is $-1$, and
\eqref{eq:line-size} gives
\[
             2R=2R-2\eta+2(1-\eta)j\le2R-2\eta_0 .
\]
Thus $c_{X^\sigma}$ extended by the identity sends $q'$ into
$\sigma_{\dR}D$. The first coordinate fixes the multiplier to one.
It follows that
\[
                c_{X^\sigma}(e')=\sigma_{\dR}c_X(e).
\]
Algebraic base change places the right side in $F^0_{\Hdg}$.
Rationality of $e'$ now gives type $(0,0)$. The de Rham identity
determines the same rational vector for every prime.

If $\sigma(\mathrm i)=-\mathrm i$, apply this result to
$\kappa\sigma$, where $\kappa$ is ordinary complex conjugation.
The antiholomorphic map on complex points induces a rational
map on Betti cohomology. Integration on conjugate chains gives
compatibility with de Rham conjugation, and functorial comparison
gives the \'etale transport. On the Tate generator the common
sign is $(-1)^p$ since conjugation inverts roots of unity.
Applying conjugation again proves the assertion for $\sigma$.
\end{proof}

\subsection{Passage to a complex fibre}
\begin{proof}[Proof of Theorem~\ref{thm:AH}]
Choose a finitely generated field of definition over $\Qbar$
for $X$, and spread $X$ to a smooth projective family over
a smooth irreducible affine $S/\Qbar$ with the given complex
fibre at a point $x$ generic over $\Qbar$. Take the connected
finite \'etale cover $T\to S_\C$ of Corollary~\ref{cor:spread}
carrying the section $\tilde e$ through $e$. Choose a point
$t_0$ above $s_0\in S(\Qbar)$. The conclusion for $\tilde e_{t_0}$
holds by Proposition~\ref{prop:number}, since the fibre at $s_0$
descends to a number field.

We spell out the simultaneous form of Principle B
\cite[\S2]{D}, \cite[Theorems~36--37]{CS}.
For the pulled-back family over $T$, choose a smooth projective
compactification of its total space. The global invariant cycle
theorem \cite[Theorem~4.1.1]{DII} lifts the section at one point
to a rational Betti class $b$ on the compactification. Restriction
of $b$ gives a flat section, so equals $\tilde e$ everywhere.
Conjugate the de Rham realization of $b$ and each of its
\'etale realizations separately. Their restrictions to the
conjugate family again give flat sections by functoriality.
At $\sigma(t_0)$ they agree with the realizations of a single
rational vector. Connectedness of $T^\sigma$ and comparison of
parallel transport therefore give the same agreement at the
conjugate of the chosen lift of $x$. Type $(0,0)$ follows from
$F^0$ and rationality. This argument uses only the restrictions
of $b$ and makes no absoluteness assumption on $b$ itself.

For a possibly nonsurjective embedding $\C\hookrightarrow\C$,
take a finitely generated field containing the coefficients of
$X$ and of the de Rham vector. The restriction of the embedding
to its algebraic closure in $\C$ extends to an automorphism of
$\C$ by matching transcendence bases. The de Rham calculation is
the same, and invariance of \'etale cohomology under algebraically
closed extension gives the same transport at each prime.
\end{proof}

\begin{corollary}[One field for all primes]\label{cor:onefield}
Let $X$ be defined over a finitely generated $K\subset\C$.
For a finite list of rational Hodge classes there is one finite
extension $E/K$ over which all their de Rham coordinates are
defined and all their \'etale realizations are fixed, at every
prime simultaneously.
\end{corollary}
\begin{proof}
In a $K$-basis the orbit of each de Rham vector under
$\Aut(\C/K)$ is countable by Theorem~\ref{thm:AH}. Indeed the
$K$-model identifies each conjugate variety with the same
complex variety, so all these vectors lie in the comparison
image of one rational Betti space.
A coordinate transcendental over $K$ has uncountably
many such conjugates. Indeed $K$ is countable and any two
elements transcendental over it can be carried into one another
by matching transcendence bases and extending to algebraic
closures. The finitely many coordinates therefore generate a
finite extension $E/K$. Any element of $\Gal(\overline K/E)$
extends to an automorphism of $\C$ over $E$. Theorem~\ref{thm:AH}
identifies its action at every prime with the rational class
specified by the fixed de Rham vector.
\end{proof}

\section{Rational equations at each prime}\label{sec:rational}
We give the fixed-point version of the orbit descent
of \cite[Theorem~6.1 and Lemma~6.2]{M} and
\cite[Proposition~15.1]{Z}. This explains exactly where an
arbitrary prime is used. The argument takes place over a number
field. We may shrink to any finite-index open arithmetic subgroup
before taking an orbit if the Zariski closure of the image is connected.

\begin{lemma}\label{lem:orbrat}
For a pure system $W$ as in Proposition~\ref{prop:line}, let
$\Gamma$ be the arithmetic image after making its Zariski closure
connected. For a rational Betti vector $e$ the $\Q_\ell$-span of
$\Gamma e$ is the scalar extension of a rational subspace.
\end{lemma}

\begin{proof}
The zero case is immediate. Use a Tate twist $Y$ of $W^\vee$
with all Hodge indices nonnegative, pure of weight $w\ge0$.
Take the fixed extension $E$ for the Hodge comparison of $Y$,
enlarged to preserve the lattices. In the proof let $\Gamma$ denote
the simultaneous image on $W$ and $Y$. Its projection to $W$
is still dense in the original connected group. In a rational Tate
basis the action on $Y$ is the contragredient action multiplied
by a scalar unit. This preserves the annihilator of the orbit,
even if the twisting character does not factor through the action
on $W$. Write $\Lambda$ for the Betti lattice of $Y$ and view
$e$ after scaling as a primitive row. Write
\[
 Y[b]=\ell^{-b}\Lambda/\Lambda,\qquad
 D[b]=\ell^{-b}\Lambda_D/\Lambda_D,\qquad
 \Lambda_D=D\cap\Lambda
\]
for a rational subspace $D$. The latter group embeds in the former
by saturation. On an $h$-digit band, $Y[b]$ with $b\le h$ denotes
the subgroup at the lowest $b$ positions.

For integers $m\to\infty$ put $u=\ell^m$ and let
$\Delta_*\subset Y[m]$ be the annihilator of the orbit of $e$.
It is stable. Pass to a subsequence and choose rational spaces
$D=D_m\subset\ker e$ of the least possible constant dimension
on any subsequence such that
\[
    \Delta=\ell^j\Delta_*\subset D[m],\qquad
    j=o(m),\qquad D\text{ has a basis of height }u^{o(1)}.
\]
Height here bounds the actual numerators and denominators.
The space $\ker e$ works initially. In fixed dimension a basis
of this height can be replaced by an adapted unimodular basis of
$\Lambda$ with the same kind of bound, by successively clearing
denominators, taking primitive vectors and using extended gcd.

For some $\epsilon>0$ every nonzero integral row on $\Lambda_D$
killing $\Delta$ has sup norm greater than $u^\epsilon$ for
all large $m$. Otherwise a diagonal subsequence gives a nonzero
row of subpower height. Divide by its content and multiply $\Delta$
by the $\ell$-part of that content, losing only $o(m)$ digits.
The resulting group lies in the kernel of the primitive row at
level $m$, contradicting minimality.

\paragraph{Detection of stability.}
Suppose $D\otimes\Q_\ell$ fails to be stable along a subsequence.
Let $t$ be the largest depth with $D[t]$ stable. Equivalently it is
the least valuation of a matrix entry from $D$ to its quotient
in the adapted basis, over all group elements. If $t>m$ replace
the scale $u$ by $\ell^t$ and $\Delta$ by $D[t]$ for this stability
test alone. All basis heights remain subpower and the character
bound then holds with $\epsilon=1/2$. Renaming the new depth
$m$, we may suppose $t\le m$. Pick $g$ realizing the minimum.
Choose
\[
  k=\lceil u^\nu\rceil,\qquad s=\lceil\tau\log_\ell k\rceil,
  \qquad 0<\tau<1/(4n^2),\qquad R=D[t+s],
                 \quad n=\operatorname{rank}\Lambda .
\]
The orbit of $R$ has at most $\ell^{n^2s}$ elements since the
reduction at depth $t$ is fixed and one can count lifts of a basis.
Use the packets for $R,gR$ over $E$, of masses at least
$\ell^{-n^2s}/[E:\Q]$. Thus the comparison applies with
$\alpha=1/2$. The group $\Delta$ is stable at its full precision.

Let $p$ bound the Hodge indices above. Fix a left endpoint $-B$
so negative that the state with weight zero and both indices $p$
is cold on $[-B,-B+1]$, by the tail assertion of
\cite[Theorem~5.2]{M}. Choose $\nu>0$ with
$\nu(B+w/2)<\epsilon/2$. Now choose a fixed right endpoint above
$w/2$ large enough that the band length $h$ in digits satisfies
$h\ge\max(m,t+s)$. This order of choices is possible since
$m=O(\log k)$ for fixed $\nu$. Put $X=L_H(Y)$ on this band
and let $\pi$ be the projection modulo $\Delta$. Use both copies.
Test the arrow
\[
                   \pi|_R:\ {\rm hot}_R\longrightarrow\pi_!X .
\]

In the translated packet a coordinate row killing $D$ maps $gR$
onto the subgroup of depth $s$ on a single coordinate in each
copy. It has subpower entries and respects weights and both
filtrations into the weight-zero target with both indices $p$.
It kills $\Delta$, hence gives an arrow on the quotient. The
lowest $s$ positions in the target are cold. A surjection from hot
to this cold subgroup of hot size $2\tau$ is impossible.
Thus the test fails there.

In the first packet put on $\Lambda_D$ the weight-$w$ marker
$J$ with both indices zero. Inclusion gives an arrow to $X$
because the Hodge indices of $Y$ are nonnegative. We claim
$J/\Delta$ is hot. Indeed every nonzero label in the annihilator
of $\Delta$ on $D[h]$ has shortest periodic sup norm greater than
$u^\epsilon$. Restriction to $D[m]$ uses the same integer row.
The label reading of $J$ is by boxes of side
$k^{B+w/2+o(1)}<u^{\epsilon/2}$. In particular the separation
exponent is strictly larger than $B+w/2$ in base $k$.
Lemma~\ref{lem:marker} with threshold $a=w/2$ gives the claim.
The tested arrow now factors through the hot quotient
of $J$, so holds. This contradicts comparison and proves stability.

\paragraph{Recovery of the rational space.}
Let $c$ be the dimension of the exact $\Q_\ell$-annihilator
of $\Gamma e$. Since $D\subset\ker e$ and $D\otimes\Q_\ell$
is stable, $\dim D\le c$. The saturated lattice in the exact
annihilator contributes at least $\ell^{mc}$ elements of
$\Delta_*$. Multiplication by $\ell^j$ loses at most $\ell^{nj}$
elements in the kernel. Consequently
\[
                 mc\le m\dim D+nj,\qquad j=o(m).
\]
Thus $\dim D=c$ eventually and one such $D$ gives a rational form
of the annihilator. Dualizing proves the lemma.
\end{proof}

\section{The Mumford--Tate comparison over number fields}\label{sec:groups}

\subsection{Scope of the dyadic theorem}
Theorem~15.3 of \cite{Z} already identifies the dyadic group
for path-geometric systems on level. To apply it over a number
field, take the base to be a point. The unit on a point
is an allowed anchor in \cite[Definition~6.5]{Z}.
Definition~6.7 there includes compatible subquotients of the top
cohomology of smooth affine varieties with these constant coefficients,
and permits Tate twists of either sign. To see the inclusion explicitly,
take a Jouanolou affine-space bundle over $Y_i$. The total space
is smooth affine and has the same cohomology, compatibly in Betti,
de Rham and \'etale realizations. Increase its dimension if needed
by multiplying by affine space. Successive general affine hyperplane
sections down to dimension $a_i$ are injective on degree $a_i$
cohomology by affine weak Lefschetz. All choices can be made over
a finite extension. This is also the affine presentation in
\cite[Lemma~8.1]{M}. Use components separately and ignore zero groups.

Trivialize the arithmetic action on the lattice modulo four by a
finite extension, also adjoining $\mathrm i$. The group over that
extension has connected Zariski closure as in \cite[\S15.1]{Z}.
For example, each matrix congruent to $1$ modulo four has all
eigenvalues in $1+4\overline{\Z}_2$. Their multiplicative group
is torsion-free by the logarithm, so the closure of the cyclic
group is connected, including its unipotent part.
The identity component is unchanged under a finite extension.
Theorem~15.3 of \cite{Z} now gives the equality over $\Q_2$ at
a number field point. The passage to $K$ of positive transcendence degree is addressed in Section~\ref{sec:spread}, where the distinction between the
generic Mumford--Tate group and the group at the chosen fibre is essential.

\subsection{The equation-space criterion}

Take the notation of Theorem~\ref{thm:MT}. We work with the ambient group $P=\prod_i\GL(V_i)$ over $\Q$,
including the separate Tate line as one of the $V_i$. For a closed
subgroup $J\subset P$ over a characteristic-zero field, denote by
$I_D(J)$ the polynomials of total degree at most $D$ in the block
matrix entries vanishing on $J$. Denote the full space of polynomials of degree at most $D$ by $\mathcal P_D$. Right translation
\[
                     (g f)(X)=f(Xg)
\]
is a left representation and $I_D(J)$ is $J$-stable. For some finite
$D$ the stabilizer of $I_D(J)$ inside $P$ is exactly $J$. Indeed
take generators of the ideal in the localized coordinate ring of
$P$, clear determinant denominators, and take $D$ at least their
degrees. If $g$ preserves $I_D(J)$, evaluate $gf$ at $1\in J$.
This gives $f(g)=0$ for the defining polynomials, as required.
The argument works after scalar extension. All groups here are
reduced in characteristic zero.

Each space of matrix entries in a given row carries the original
vector representation, by $v\mapsto(X\mapsto(Xv)_r)$ for the
chosen row $r$. Homogeneous polynomial spaces therefore occur
inside tensor powers of sums of the $V_i$ via symmetrization.
Equivalently one can multiply words in the rows to obtain an
equivariant surjection from tensor powers, then dualize for the
dual polynomial space. Assign each row in block $i$ its weight
$w_i=a_i-2b_i$. The weight of a monomial is the sum of these
weights with multiplicities. Write $\mathcal P_{D,w}$ for the
span of the weight-$w$ monomials. These are rational, pure
systems of weight $w$. They are compatible summands because
the permutations and symmetrizers are defined on every realization.

\subsection{The reverse inclusion at a number field point}
Let $H=G_{\ell,K}^\circ$. Replace $K$ by a finite extension so the
image $\Gamma$ has Zariski closure $H$. We first show that
$I_D(H)$ is rational in the Betti marking and splits by weight.

Choose one good finite place of residue cardinality $q$ away
from $\ell$. Geometric Frobenius acts on
$\mathcal P_{D,w}\otimes\Q_\ell$ with all eigenvalues of weight
$w$, hence of complex modulus $q^{w/2}$ \cite{Weil}. The
characteristic polynomials on distinct weights are coprime.
The projectors onto the weight spaces can therefore be written
as polynomials over $\Q_\ell$ in that Frobenius by the Chinese
remainder theorem, using the full characteristic polynomials.
They preserve $I_D(H)$. Consequently
\[
   I_D(H)=\bigoplus_w I_{D,w},\qquad
   I_{D,w}= I_D(H)\cap(\mathcal P_{D,w}\otimes\Q_\ell).
\]
The Chinese remainder argument works for the full generalized eigenspaces.

Let $\lambda_w$ be evaluation at the identity restricted to
$\mathcal P_{D,w}$. It is a rational vector of the dual. Its
$\Gamma$-translates evaluate at the inverses of the group elements.
Zariski density gives
\[
 I_{D,w}=\bigl(\operatorname{span}_{\Q_\ell}
                     \Gamma\lambda_w\bigr)^\perp .
\]
Lemma~\ref{lem:orbrat} applied to the pure dual therefore supplies
a rational form $J_{D,w}\subset\mathcal P_{D,w}$.
At this stage we know only the rationality and arithmetic stability of these spaces.

For $r=\dim J_{D,w}>0$ the line
\[
                   \bigwedge^r J_{D,w}
                    \ \subset\ \bigwedge^r\mathcal P_{D,w}
\]
is rational and stable over $\Q_\ell$. The ambient exterior
power is a compatible pure system by antisymmetrization.
Proposition~\ref{prop:line} makes this line a Hodge substructure,
so $M$ stabilizes it. The stabilizer of a nonzero decomposable
exterior line preserves the corresponding subspace, since
$J_{D,w}$ is the kernel of wedging with a generator of the line
on $\mathcal P_{D,w}$. Zero subspaces need no test.
We conclude that $M_{\Q_\ell}$ stabilizes $I_D(H)$. Taking $D$
large gives
\begin{equation}\label{eq:reverse}
                              M_{\Q_\ell}\ \subseteq H .
\end{equation}
This argument uses the equation subspace of $H$ directly, so reductivity of $H$ is not a hypothesis.

\subsection{Hodge tensors give the forward inclusion}
For $M$ itself the spaces $I_D(M)$ are rational by definition.
They split by weight because the real scalar subgroup of the
Hodge homomorphism acts by $t^{w_i}$ on $V_i$.
Take the exterior line of each nonzero weight piece as above.
It is a rational Hodge substructure, since the Hodge
homomorphism preserves the subspace. A rational Hodge line
has type $(j,j)$ for some integer $j$. Twisting it by $j$ yields
a vector of type $(0,0)$ in a compatible tensor construction
including the Tate line. At a number field point
Proposition~\ref{prop:mtforward} gives an open stabilizer of
this vector. Hence $H$ preserves the original line. Applying
the same finite-degree stabilizer criterion gives
\begin{equation}\label{eq:forward}
                              H\ \subseteq M_{\Q_\ell}.
\end{equation}
This proves equality over number fields using only Hodge-flag
tests at points.

\section{The group comparison over finitely generated fields}\label{sec:spread}

We prove Theorem~\ref{thm:MT} for the given embedding $K\subset\C$.
We give two arguments for the forward inclusion. The second
shows that the group comparison can be obtained independently
of the comparison between different embeddings in
Section~\ref{sec:places}.

\subsection{The forward inclusion from absolute Hodge classes}
For $M=\MT(V)$ use the finitely many determinant lines of the
weight pieces of $I_D(M)$ from Section~\ref{sec:groups}, each
twisted to type $(0,0)$. Choose rational generators. The weight-zero
tensor constructions containing them embed into sums of
$H^{2p}(Z)(p)$ for products $Z$ of the given varieties by
K\"unneth and Poincar\'e duality. Indeed duals can be replaced by
complementary degrees with twists, and total weight zero then
forces the total cohomological degree to be twice the resulting
twist. The tensor symmetrizers and alternating projectors are
compatible with all realizations. Components of different dimensions
may be separated over a finite extension.

Apply Corollary~\ref{cor:onefield} to this finite list of classes.
The same finite extension fixes all the generators at every prime.
The connected arithmetic group $H=G_{\ell,K}^\circ$ therefore
preserves the untwisted determinant lines. The equation-space
criterion gives \eqref{eq:forward} over $K$.

\subsection{The reverse inclusion by specialization}
Take a smooth geometrically irreducible spread $S$ over the relative
algebraic closure $K_0$ of $\Q$ in $K$, with function field $K$.
Then $K_0$ is a number field. Shrink $S$ so that all the families
are smooth projective. The embedding $K\subset\C$ specifies a point
$x\in S(\C)$ generic over $\Qbar$ on the chosen geometric base.
The arithmetic image of $\pi_1(S)$ on our list is the original
Galois image, by smooth proper base change and the surjection from
the generic Galois group for a normal integral base.

Use a simply connected complex neighbourhood $B$ of $x$ with one
flat Betti marking. For each $y\in B\cap S(\Qbar)$ the arithmetic
image at $y$ over its number field is contained in that of
$\pi_1(S)$ after transport to this marking. Indeed the path inside
$B$ gives the same change of base point on all finite levels by
comparison. Passing to identity components and using the number
field case gives
\[
                 \MT(V_y)_{\Q_\ell}\subseteq H
              \qquad\text{for every } y\in B\cap S(\Qbar).
\]
Let $M_*$ be the rational algebraic group generated by these
rational groups in the marked space. Its formation commutes with
scalar extension. To see this, test polynomials of bounded degree
on all finite products of the groups. For each product the space of
vanishing polynomials is the kernel of pullback by the multiplication
map to the coordinate ring of the product. This is defined over
$\Q$. The intersection for all products reduces to a finite
intersection in each bounded degree by finite dimensionality.
These give the equations of the closure of the union of all such
products inside the ambient block group. Thus
$(M_*)_{\Q_\ell}\subseteq H$.

Algebraic points are dense in $B$ by local \'etale coordinates.
For each fixed element of the real Deligne torus the Hodge
operator varies continuously with the fibre in a flat marking.
Its values on the algebraic points lie in $M_*(\mathbb R)$.
By closedness the same is true at $x$. Hence $\MT(V_x)\subseteq M_*$
by the defining minimality. This proves \eqref{eq:reverse} over $K$.

\subsection{A forward inclusion using only Hodge filtrations}
We can also deduce \eqref{eq:forward} one prime at a time from
Proposition~\ref{prop:mtforward} and Corollary~\ref{cor:spread}.
Transport the same list of Hodge tensors in the spread above.
They have finite geometric monodromy orbits and every translate
is Hodge, by Corollary~\ref{cor:spread} applied to their product
presentations. The geometric \'etale fundamental group has the
same finite orbits at $\ell$ by density and continuity.

After a finite extension of the constants choose a rational point
$y$ of the spread. Use a path to $y$ to transport the finite list,
including every geometric translate. By the fixed-point Hodge
test in Proposition~\ref{prop:mtforward}, over a further finite
extension the Galois section at $y$ fixes this list pointwise at
$\ell$. The geometric group permutes the list. Together these
two subgroups generate the arithmetic image by the fundamental
group exact sequence. It follows that each orbit is finite, so
the identity component of the arithmetic closure fixes every
detecting tensor. This gives \eqref{eq:forward} without using
Theorem~\ref{thm:AH}.

\begin{proof}[Conclusion of Theorem~\ref{thm:MT}]
The two inclusions give equality for the enlarged list containing
the Tate line. Projection to the original factors takes the
joint Mumford--Tate group onto the required Mumford--Tate group
by minimality, applying it also to the inverse image of the
latter. On the arithmetic side the image of an algebraic group
homomorphism is closed and taking the identity component commutes
with surjective homomorphisms in characteristic zero. Thus
projection gives the asserted equality on the original list.
\end{proof}

\appendix
\section{Changing the prime at a number field point}\label{sec:odd}

\begin{proposition}\label{prop:odd}
Fix an odd prime $\ell$. For a fixed finite list of pure systems
at a number field point formed from smooth projective cohomology
by Tate twists, tensor products, duals, direct sums of one weight
and compatibly presented direct summands, the wire calculus of
\cite[\S5.1]{M}, the flag states of \cite[Theorem~5.2]{M},
and the simultaneous comparison of \cite[Theorem~5.5]{M} for
Hodge flags, including the standard profile, hold with
$\ell$-adic arithmetic data. Here compatibility means that the
maps in the presentation preserve the Betti Hodge structures
and agree under comparison with algebraic horizontal de Rham maps
and Galois-equivariant $\ell$-adic maps after a common finite
extension.
Different systems in the list may have different weights.
The same change is valid for
$\Q(0)\oplus H^{2p}(Y)(p)$ in Lemma~\ref{lem:places} for the
prescribed de Rham line and the subgroup generated by a primitive
column in the $\ell$-adically completed lattice fixed by
$\Gal(\overline K/K)$. Both embeddings agree on $\Q(\mathrm i)$.
The fixed extensions and constants may depend on $\ell$. The level of a band of $b$ digits
is $\ell^b$, and digit $j$ has position $j\log\ell/\log k$.
\end{proposition}

\begin{proof}
We give the changes in the proofs. The model is
\cite[Appendix~A]{PS}, which changes the label radix to five
for a comparison involving a finite place. Here both measurements
are archimedean. The radix affects the labels on the cohomology
lattices. Replica doubling, the two sectors of the transport
matrix, and the Fourier windows in \cite[\S12]{M} keep their
original sizes. Constants may depend on the fixed prime. The
dyadic comparison at moving points in Proposition~\ref{prop:mtmoving}
will not be needed at an odd prime. In particular the only
arithmetic families in this section vary in the auxiliary
variables of the specialization theorem.

\subsection*{Templates and residues}
Use \cite[Appendix~A.1]{PS} with $\ell$ in place of five.
Include $\mathrm i,\sqrt2,\sqrt\ell$ and a primitive $\ell$-th
root $\zeta$ in the coefficient field. The roots of unity for
the branch cover are adjoined at fixed $k$.
For a label field $D=\mathbb F_{\ell^m}$
the normalized Fourier matrix has entries
\[
 |D|^{-1/2}\zeta^{\operatorname{Tr}_{D/\mathbb F_\ell}(xy)} .
\]
It is unitary at every complex embedding. Conjugating $\zeta$
permutes the frequencies and the choice of square root contributes
a common sign. The trace formula works for every $m$ over the
same coefficient field. The square of the transform negates the
label, which preserves the shared tensor by relabeling all taps.
Opposite transforms of a pair $(u,u+f(x))$ give equal frequencies
and the character evaluated on $f(x)$ by orthogonality. Thus the
mask and inverse transpose calculations of \cite[\S\S B6--B8]{A}
use the same additive code and cut ranks with alphabet size
$|D|$. For example if the two bases each have $n$ forms,
$j$ masked pairs straddle a cut, and the forms with both legs
opposite the hub have rank $a$, the rank of the cut is
$|D|^{j+a}$. Indeed each pair seen on the opposite side supplies
one arbitrary entry and the complete pairs additionally supply
$a$ independent differences. The hub side sees $n$ independent
inputs and one free entry for each pair meeting it. Dividing
the product of the two projection orders by the order $|D|^{3n}$
of the full additive code gives the formula by
\cite[Theorem~A.1]{ATG}. Thus the cut calculation gives
the template comparison for either radix.
The four distinct projective lines exist even over
$\mathbb F_3$. For longer lists of distinct Vandermonde parameters
the extension degree tends to infinity at positive limiting rate.
The three-line calculation factors over an additive basis. The
balanced switches in \cite[\S B9]{A} have integral permutation
endpoints, and the bridge in \cite[\S A10]{A} allows arbitrary
dimensions by taking powers and padding. Impose the countable
tests of \cite[\S B10]{A} for both radices by exhausting growing
finite lists. Segment lengths and the coefficient field are fixed
through each cloud limit. In the auxiliary supply of
\cite[\S D1]{A} include infinitely many copies of each of the two
prime-power types, subject to the same bound on log dimension
divided by cloud length. At equal bottom, top and tap positions
the product is the shared tensor for the product alphabet. Moving
the finitely many factors of an approximation into any subsupply
containing infinitely many of each type proves the same invariance
under re-embedding and the centred product rule.

In \cite[\S D]{A} use the controls of \cite[Appendix~A.2]{PS}.
For a controlling label $x\in X$ include a spare copy of $X$ and
enough binary factors at the lower anchor to make the enlarged
target size $d\ge8$. Controlled translation on the spare copy
and constant permutations generate a subgroup whose fibrewise
even part contains the diagonal $A_d$. On any pair of distinct
fibres its projection strictly contains the diagonal, by conjugating
with translation and using the trivial centralizer of $A_d$.
Simplicity then gives the full pair. Inductively a proper subdirect
product would express one factor as a quotient of the product of
the others, hence identify it with just one of them, contrary to
the pair assertion. Thus all controlled even permutations occur.
Duplicating a desired permutation on the two branches of one bit
makes it even. Cancel the added factors by the product isometry
at fixed $k$, before any growing-alphabet limit. Apply the entropy and
hashing arguments to pure $\ell$-power alphabets after cancelling
the ancillary bits. Use balanced cells of $\ell$-power size.
For balanced readings $S,S'$ of a uniform $\ell$-power label
and a rate $0<r'<H(S\mid S')$,
the hash on $m$ copies has
$\ell^{\lfloor mr'/\log\ell\rfloor}$ outputs. Its size divides
the size of the $S$ alphabet on the copies, and its product with
the size of the $S'$ alphabet divides the full size since
$r'+H(S')\le H(S,S')$ and the entropies of the balanced
marginals are the logarithms of the orders of their ranges. At
zero conditional entropy use the constant hash. This gives the
exact rebalancing used in \cite[Lemma~H.4]{A}. For unbalanced
statistics use the typical-set refinement of \cite[Lemma~D.2]{A},
rounding the log cell count up in multiples of $\log\ell$.
In the passage between cyclic and split
subtraction each borrow is still a binary choice. The conditional
entropy cost per coordinate in \cite[\S10.2]{M} is at most $\log 2$.
These give the residue, size and arrow rules in \cite[\S5.1]{M}.
This gives the reading inequality and grading rules for
the boxes of Lemma~\ref{lem:marker} at this prime.

For the permutation bounds in \cite[\S E]{A} subdivide each
digit change into transpositions with specified endpoint values.
There are at most $\ell^2$ choices per position. In the
fixed-difference matching argument of \cite[Appendix~A.2]{PS}
the graph on the $2\ell$ letters above a pair is connected.
Transpositions within each fibre and one translated edge generate
the desired swap by a word of length bounded in terms of $\ell$.
In the random routing of an involution on $b$ digits, use one
independent uniform intermediate vertex per pair. At step $j$ on
either side, at most $\ell^j$ starts can reach a given vertex,
each with probability $\ell^{-j}$. The load has exponential
moment at parameter one bounded by $\exp(e-1)$. Taking a union
bound over $2b\ell^b$ choices gives maximum load $O_\ell(b+1)$
for some routing. Path lengths are at most $2b$, so the number
of disjoint-path stages is polynomial in $b$. Splitting by
position and pair of values preserves this bound. A buffer of
$h$ digits fails to predict a borrow
with probability at most $\ell^{-h}$, and a single digit swap
crosses a block boundary only within $\ell-1$ digit units.
For the low tails of \cite[\S E5]{A} add a fresh cold digit
to an output digit. Conditional on the value added, this is
a product of at most $\ell-1$ transpositions. In the section
coordinates for $X-Y$ the change is on $X$, on $Y$, or on
both with a fixed signed increment after subdivision. With a
buffer of $\lfloor i/2\rfloor$ places, the exceptional pairs
at depth $i$ have fraction $O_\ell(\ell^{-i/2})$ independently
of the total band width. Each is part of a fixed-difference
matching. The error for that matching is bounded by a constant
times the fourth root of this fraction by the fresh-digit
argument of \cite[Appendix~A.2]{PS}. The reverse addition is
allowed by the lower cap. Three additions with signs give a
signed swap. The error bounds are summable over $i$.

The baker transformation implements $\operatorname{diag}(\ell,1/\ell)$,
the residual scale lies in $[1,\ell]$, and the shear coefficients
in $\Z[1/\ell]$ are dense. If $\ell^h g$ and $\ell^h g^{-1}$
are integral, the product is $\ell^{2h}I$, so the Smith shifts
lie in $[-h,h]$ as required for restriction to a finite band.
The inner full-band limit in \cite[\S E8]{A} is taken at fixed
$k$. The error exponential in radius still dominates the
square-root growth of the defect Lipschitz bound. The Maxwell
self-defect $mT\log(2)/2$ in dimension $m$ and cap width $T$
comes from the Euclidean rotation and is independent of the
digit radix.

\subsection*{The two orientations and the theta comparison}
Use \cite[Appendix~A.3]{PS}. The exterior operations and the
two theta rows retain their binary indices. A fresh bit at the
same quantum temperature allows the pairwise operations on an
odd alphabet, and cancels afterwards. For a cyclic register of
order $L$ an odd radix power, the list from $-(L-1)/2$ to
$(L-1)/2$ gives each frequency once. For the symmetric coupling
argument use pairs of a matching and its negative on all but one
of $\ell^h$ repetitions. On the last, pair opposite entries
and match one leftover zero in each list. The excess quadratic
cost is bounded by $2\ell^{-h}$ times the sum of the second
moments. In cyclic subtraction use the staggered endpoints of
\cite[Appendix~A.3]{PS}. With $P=Y-X$, the pairs $(X,P)$ and
$(P,Y)$ each determine the lower words of $X,Y$ modulo $\ell^j$,
hence the borrow into the next digit. At a fixed word length
the offsets can be strictly ordered by significance, so in a
neighbourhood of the join both lower intervals contain the
interval being corrected. The digitwise argument uses only
pairwise independence of the three forms $X,Y,Y-X$ over
$\mathbb F_\ell$. Letting the offsets decrease to zero at
that fixed word length gives the same geodesic crossing.
The cyclic Fourier recursion comes from
\[
 \frac{(a\ell^{d-1}+b)(\ell c+e)}{\ell^d}
 \equiv \frac{ae}{\ell}+\frac{be}{\ell^d}
            +\frac{bc}{\ell^{d-1}}\pmod{1},
\]
with one digit transform at each step.

For a common choice covering $\ell=3$ as well, take the fixed
subgroup $\Gamma(4)$ in the theta and homogeneous energy
arguments of \cite[\S\S F9--F14, G2, G5]{A}. The level-three
group there is used to fix a shift and to provide a
fixed torsion-free finite-area quotient. Here $\Gamma(4)$
fixes the shift below. Its index in the projective modular
group is $24$, the six cusps have width four and its genus is
zero \cite[\S H5]{A}. The cusp calculations permit a further
finite cover at each fixed resolution to clear the denominators
of column orders. Distances descend to the fixed quotient, so
the Poincar\'e constant in the heat comparison is independent
of the resolution. Homogeneous energy density is constant and
integrated energy scales by area, as can also be seen by pulling
both levels back to $\Gamma(12)$. Thus the rank-two calculation
of \cite[\S H5]{A} still takes place on a punctured sphere.
Take $P,M,N$
powers of $\ell$, $P\asymp\sqrt{k}$, $N=P^2M$ for a symmetric
band, and use
\[
 s\in\big((PM)^{-1}\Z/(N/P)\Z\big)^2,\qquad
 Ps+(N/4,0)=a+f\pmod N,\qquad f\in[0,1)^2 .
\]
The shift is fixed modulo $N$ under this subgroup. The integer
and fractional labels are independent and uniform on their
respective grids. The first fractional coordinate has the form
$j/M+N/4$ modulo one, whose double cannot be integral since
$MN$ is odd. After any integral unimodular change the grid is
still a translate of the mesh of step $1/M$, and $2f$ is still
nonintegral. Its coordinates have denominators dividing $4M$.
Thus $f$ stays at least $1/(8M)$ from the half-lattice and the
fraction within distance $u$ is $O(u^2)$. The nonzero frequencies
have the corresponding bound at zero with mesh $1/N$. This gives
the determinant and logarithmic moment bounds of the theta
calculation. More explicitly, for a nonzero frequency $\rho$
and a real half-lift $w$, the two possible zeros require $2f$
or $2w$ integral. Both are excluded. With $u=e^{-t}$ the
mesh counts give tails $O(e^{-2t})$ for the negative logarithms
of the distances. The determinant identity uses the original
integer theta series with its two parity classes. The zero
frequency has the identity block. The binary Fourier matrix on the two rows retains
its normalization. In the correction at zero frequency move
the whole ancillary bit. Encode only the zero-frequency event
on the pure $\ell$-power frequency alphabet as in
\cite[Appendix~A.3, lines 12707--12718]{PS}. The change in the cusp rates from removing
digit $j$ is $O_\ell(\ell^{-j})$, giving a summable contribution
$O_\ell(1/k)$ to the energy estimate. Also
$2\log P=\log k+O_\ell(1)$.

For \cite[Lemma~G.8]{A} take the two parameters $P_0(z)$ and
$P_0(1-\bar z)$ with $P_0(z)=2z^2-z$, as in
\cite[Appendix~A.3]{PS}. Their center values are $0,1$.
On the coincidence line the value at $1/2+iy$ is $-2y^2+iy$.
Choose the largest radix power $q\le k^2$ and $y=j/q$ on the
specified segment. The nearest hole contributes
$O(k^{3/2}/q)=o(1)$ in the harmonic measure estimate. The
denominators divide $q^2\le k^4$, so the enlargement by
$\lceil5\log k/\log\ell\rceil$ digits suffices. This supplies
both orientations on the finite bands. In the sweep of
\cite[\S G4]{A} take $A>C_0\log\ell+2$ for localization radius
$C_0k$. The dyadic secant steps in \cite[\S G4]{A} and the
padding of multiplicities in \cite[\S G9]{A} have no dependence
on the label radix. The geometric level four for the Cayley change of basis
in \cite[\S H5]{A} and \cite[\S9]{M} clears its fixed denominators.
The weight-$m$ multiplier in \cite[\S9]{M} is now
$\ell^{d_m}\asymp k^{-m/2}$. Its threshold tends to $m/2$.
The nonzero Gaussian off-diagonal entries of the unipotent in
\cite[\S H5]{A} still give full rank on the two real copies.
If one such entry is $a+ib$, its determinant $a^2+b^2$ costs at
most $v_\ell(a^2+b^2)$ digits. No splitting of $\ell$ is required.
In the small shear calculation of \cite[Proposition~F.15]{A} take
$K\asymp k^{(1-\beta_+)/2}$ a power of $\ell$. Its symmetric
list contains each residue once and
$\log K/\log k\to(1-\beta_+)/2>0$. The same subharmonic
estimate applies since $K^2 k^{\beta_+}/k=O_\ell(1)$.
This gives the positive lower bound for the active length used
in \cite[\S9]{M}. The remaining frame and perturbation estimates
there use only the indicated shifts and bounded rounding errors.

\subsection*{Arithmetic preparation for varying seeds}
For the Hodge-flag assertion, after a common finite extension
use arcs constant in the deformation variable $s$. Retain the
cusp parameter $|w|=\exp(-Ck)$ for each block, with one sufficiently
large band and then a common $C$ for the finite list. Cusp
extraction gives a constant specializing disk, uniformly in the
phases, as in \cite[lines 6421--6426]{M}. Poincar\'e duality and
K\"unneth give the required presentations. In particular
$H^i(Y)^\vee=H^{2d-i}(Y)(d)$ for $d=\dim Y$ and $Y$ of pure
dimension. Treat components separately if necessary.
The tensor construction of \cite[lines 3992--4026]{M} realizes
both signs of the Tate twist using $H^2(\mathbf G_m^2)(1)$
and its dual. Each resulting block before cusp extraction is
pure of weight zero, even if its output has another weight.
The weight filtration of the limit and the shift by $m/2$ on
each weight-$m$ grade supply that output weight. On a pure
output the moving weight scaling is scalar, so fixed adapted
frames remain available for the subgroup residue of a rational
line. No compatibility of that line with the Hodge decomposition
is required.

In the cusp realization of \cite[Proposition~8.2]{M} use proper
base change and comparison with $\Z/\ell^b\Z$ coefficients.
Each finite inertia image is killed by a power pullback.
Take the inverse limit and invert $\ell$ before taking rational
projectors. Saturated sublattices inject at every level, and
a fixed isogeny costs a bounded number of digits. This also
applies to the geometric diagrams generating the transverse
line in Lemma~\ref{lem:places}.

For \cite[\S11.1]{M} use frames at level $\max(\ell,\ell^b)$.
The rectangular frame identity uses the diagonal idempotent
of a finite torsor and holds for every finite group. We spell out
the radius estimate because the extra parameter $s$ in the line
construction can vary. In \cite[Proposition~11.2]{M}, at a finite
place work over a complete algebraically closed extension with
a unit $u$ of transcendental residue over the initial residue
field. On the slice $s=uz$ in the local line parameter $z$,
the coefficient at total exponent $t$ satisfies
\[
 \left|\sum_{i+j=t}c_{ij}u^i\right|_v
       =\max_{i+j=t}|c_{ij}|_v .
\]
Indeed the sum is finite by the pole bound, and reduction after
division by a largest coefficient precludes cancellation.
Use the fixed root substitution $z=\zeta_0^{e_0}$ killing the
level-$\ell$ inertia. The fixed simple-root charts split that
level with bounded total logarithmic radius loss at our fixed
point. The kernel $G$ of reduction to this level has order at
most $\ell^{d^2(b-1)}$ for $b\ge1$ and lattice rank $d$.
On the slice $s=u\zeta_0^{e_0}$ the split initial level leaves
a torsor under $G$. At fixed $k$ the higher root chart gives its
identification with the Kummer model of inertia on some smaller
punctured disk by the convergent simple-root equations.

In the marking argument of \cite[Appendix~A.4]{PS}, take a
central subgroup of order $\ell$ at each step. The torsor of
lifts of the marked identification splits near zero, hence
extends over zero by gluing. On each smaller closed disk a
primitive character eigenspace is free of rank one over the
one-variable Tate algebra. Its generator has $\ell$-th power
a unit and its powers generate the other eigenspaces. Normalize
the unit to have constant term one. At places over $\ell$,
\[
 v_\ell\binom{1/\ell}{j}=-j-v_\ell(j!)\ge-2j .
\]
At other finite places the binomial coefficients are integral.
On a closed disk of radius $R_0$ write the unit as $1+g$ with
$g(0)=0$ and $\|g\|_{R_0}<1$. Then
$\|g\|_{R_0|\ell^2|_v}<|\ell^2|_v$, so the binomial series
gives a root there with the prescribed marking. The induction
is on the punctured base disk. Indeed two lifts of the same
isomorphism on the central quotient differ by an element of
the central subgroup. Its conjugation action is trivial, hence
the torsor of lifts is on that base disk. This gives the factor
$|\ell^2|_v^{\log_\ell|G|}$ on the initial disk. Only $e_0$
multiplies the loss on return to $z$, so the extra weighted
logarithmic loss is at most $2e_0d^2(b-1)\log\ell$.
For each fixed prescription the exponent denominator $e$ divides
a fixed integer times a bounded product of frame group orders.
Thus $\log e=O_\ell(1+\log k)$. When $j\in e^{-1}\Z$ the
divided derivative of order $h$ contributes $\binom jh$.
At a finite place over $p\nmid e$ it is integral. At a place
over $p\mid e$ its positive log norm is bounded by
$h\log|e|_v^{-1}+\log|h!|_v^{-1}\le2h\log|e|_v^{-1}$.
The bound at infinity is $O(|j|+h)$ by Cauchy's inequality.
The normalized vertices and polynomial translations in
\cite[lines 7521--7543]{M} use mode powers of order $O(D)$ for
mode number $D$. The frame heights enter only the offsets at
fixed $k$. This gives the two-variable coefficient bound
\[
 \log^+\|[s^iw^j]U^{\pm1}\|_v
 \le b_v+a_v(i+j+m),\qquad
 \sum_v n_va_v=O_\ell(1+\log k)
\]
of \cite[Proposition~11.2]{M}, with $m=O(D)+O_k(1)$.

\subsection*{Calibration and selection}
For an ideal integral shear block $A$ of full rank,
$\ell^{v_\ell(\det A)}$ times the level module lies in its
image by the adjugate formula. Discarding that bounded number
of low digits gives the independent uniform readings in
\cite[\S11.6]{M}. In fact each coset of the image is a union
of complete congruence classes at the discarded precision, so
conditional on the original external label, the retained digits
of the new one are uniform. The distance error is
$O_\ell((\log k)^{-1/2})$. In the proof of
\cite[Proposition~H.10]{A}, use the full-rank integral shear
of the spanning vectors at the cold anchor and that of the
spanning covectors at the hot anchor. Smith form bounds the two
entropy losses by $O_\ell(1)$. The resulting lower bounds on
the squared distances exhaust the full length, forcing equality.
For the passage to the cusp the scalar energy bound $o(k\log k)$
and logarithmic radius cost $O(k)$ give squared oscillation
$o(k^2\log k)$ in raw units. This proves the stated profile
calculation at the cusp as well, with size
$d_0\lim m_+\log\ell/\log k$ on $d_0$ real wires with $m_+$
upper digits. Grading and the size formula on the cusp
subquotients give the standard profile as in \cite[\S9]{M}.

In \cite[\S13.1]{M} split a mixed alphabet of size $2^a\ell^b$
into its two factors at the same temperature. On each nontrivial
replicated prime-power factor use the field of its size and
$c\ne0,1$ for the four forms there. Form the product of the
midpoints by the product isometry before applying the gate.
Pad the temperature lists separately for each radix. The mode
registers occur at the origin.
The matrices for these label changes are permutations.
The bridge and the concentration bounds of \cite[\S13]{M}
depend on log dimensions and the coefficient slopes above.
The binary padding, the places over two and the base-two dimension
factor in the bridge of \cite[Proposition~A.12]{A} are retained.
The extra radius loss at $\ell$ enters the coefficient slopes.
The branch order $e$ is independent of the cloud and replica
indices. Adjoin all required $\mu_e$ for the finite list at
fixed $k$ and take all lifts of the packets. Keep the individual
orders for the tests. In \cite[\S13.3]{M} a Taylor monomial of
$s$-degree $i$ contributes the cyclic shift by $i$ after the
Fourier change, and conjugation only reorders the list of
branches. This introduces no further field extension depending
on the growing number of samples.

At fixed $k$ the admissibility tests of \cite[\S B10]{A}
have probability tending to one conditional on each complex
place along the fixed cloud ultrafilter. Both radices may
therefore be imposed on the same samples. With tolerance
$\tau>0$, packet mass at least $\delta$ and $S=k^\beta$,
the failure bound per test in \cite[lines 9798--9817]{M} is
\[
 O_\ell\left(\frac{k(1+h_b+\log k)}{\tau^2\delta S^2}\right)
 =O_\ell\left(\tau^{-2}k^{1+\alpha-2\beta_-}\right)=o(1).
\]
Here the implicit constant may depend on the fixed test. The
estimate is uniform in the replica number after the cloud limit,
and uses the packet bound even for the shrinking packets of the
fixed-point orbit test. Exhaust finite lists by the diagonal
choice of \cite[\S14.2]{M}. At fixed $k$ take the limiting joint
law of the success indicators over all dyadic replica numbers.
Each coordinate has success probability at least $1/2$, hence so
does the union over any tail. Continuity from above gives
probability at least $1/2$ for infinitely many successes. A point
in the support of this law with infinitely many successes can
be realized on successively longer finite prefixes together with
the admissibility tests, since each cylinder neighbourhood has
positive limiting probability. No independence between replica
levels is needed. Take the grids and the common cut, then a
successful replica number above both realization thresholds.
Consequently the selection of \cite[\S14]{M} gives the
comparison for the fixed Hodge flags. For the line test use
Lemma~\ref{lem:induce} on the same geometric input. The sign
systems, finite direct image, and extraction of the selected
subquotient work over $\Z_\ell$. In particular the two packets
still use the same marked punctured lines and paths. Apply the
resulting specialization comparison as in Lemma~\ref{lem:places}.
This proves both comparisons.
\end{proof}

\phantomsection\pdfbookmark[1]{References}{references}

\end{document}